\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.09in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={Meagreness and Local Nullity of the Scalar Maass Cuspidal Locus in Marked Hyperbolic Teichmüller Space},pdfauthor={Qian Peng and Peiwei Wu}}
\newtheorem*{mainthm}{Main theorem}
\newtheorem{thm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\title{Meagreness and Local Nullity of the\\
Scalar Maass Cuspidal Locus in Marked\\
Hyperbolic Teichmüller Space}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 27, 2026}
\begin{document}
\maketitle

\begin{abstract}
In every positive-dimensional Teichmüller space of complete finite-area orientable hyperbolic surfaces with cusps and no cone points, except for the once-punctured torus, the locus carrying a scalar Maass cusp form for the trivial character is meagre and locally null. It is covered by countably many real analytic hypersurface patches, with sharp dimension on the four-punctured sphere. On the once-punctured torus, generically all cusp forms are odd under the elliptic involution and the discrete spectrum has half the Weyl coefficient. Pinching reduces the absence theorem to spheres with four and five punctures. There a reflection can protect an entire branch, and the effect of twisting is exponentially small. We extract a twist harmonic from a common-root condition on the full cluster. Uniqueness in a complex sector transfers the resulting identity to a cone, where a corner coefficient contradicts it.
\end{abstract}

\section{Introduction and geometric families}\label{sec:1}
A cusp form has to satisfy two conditions at each end. Its constant Fourier coefficient must vanish at a chosen horocycle, and so must the normal derivative of that coefficient. The first condition alone leads to an operator with discrete spectrum. Our question is how often a vector in one of its eigenspaces satisfies all the remaining conditions as the hyperbolic structure varies.

\begin{mainthm}
Let \(g\) and \(h\) be the genus and number of cusps, with
\[
 h\ge 1,\qquad 2g-2+h>0,\qquad 3g-3+h>0,\qquad (g,h)\ne(1,1).
\]
Let \(\mathcal T_{g,h}\) be the Teichmüller space of marked, connected, orientable, complete finite-area hyperbolic surfaces of curvature \(-1\) without cone points. For the trivial character, the locus \(\mathcal C_{g,h}\) of surfaces admitting a nonzero scalar \(L^2\) Laplace eigenfunction with zero mean on every cusp is meagre and locally Lebesgue null in \(\mathcal T_{g,h}\).
\end{mainthm}

Thus the complement is residual and has full measure in every smooth chart. Put \(m=3g-3+h\). In fact
\[
 m\le \dim_{\rm H}\mathcal C_{g,h}\le 2m-1 .
\]
The upper bound comes from a countable cover by real analytic hypersurface patches, the lower bound from aligned reflection seams. In particular the dimension is one for \((0,4)\). We prove the bounds in Sections~\ref{sec:2} and~\ref{sec:9}.

Every once-punctured hyperbolic torus has a half-turn that preserves its metric and forces infinitely many odd cusp forms. We show in Section~\ref{sec:17} that generically these exhaust the cuspidal spectrum, with discrete counting function asymptotic to \(T^2/4\) up to energy \(T^2\). For the types of the main theorem, Theorem~\ref{thm:char} gives simultaneous absence on all finite abelian covers unramified over the filled surface.

\subsection{The conjecture and the obstruction}
In the formulation of Sarnak \cite{Sa}, the Phillips--Sarnak conjecture predicts generic failure of the full Weyl law, and, away from the once-punctured torus, generic finiteness of the discrete spectrum. In the surface types of the main theorem, absence of cusp forms implies finiteness. Above and at \(1/4\) an \(L^2\) eigenfunction necessarily has zero means. Below \(1/4\) there are only finitely many eigenvalues, as one sees by Neumann bracketing at sufficiently high horocycles. The compact core has compact resolvent, and the angular energy on each nonconstant tail exceeds \(1/4\) times its mass. On the mean, conjugating by the square root of the circumference gives the half-line form
\[
 \int_0^\infty (|f'|^2+\tfrac14 |f|^2)\,dr-\tfrac12|f(0)|^2 .
\]
The subspace with \(f(0)=0\) has codimension one. This bounds the number of eigenvalues below threshold without excluding residual eigenfunctions.

The restriction to curvature \(-1\) is essential to the problem. The compact truncation goes back to the pseudo-Laplacian of Colin de Verdi\`ere \cite{CdV}, who studied a one-cusp problem allowing the metric on the compact part to vary. A local change of the metric there need not be a deformation through hyperbolic surfaces.

Phillips and Sarnak \cite{PS85,PS} study perturbations by adjoining scattering frequencies to the discrete spectral data. In arithmetic examples the first dissolution test can involve a central Rankin--Selberg value \cite{Sa}. Judge and Phillips \cite{JP} treat dissolution in a multiple eigenspace, and Petridis and Risager \cite{PR} give higher-order tests. Even when one vector dissolves, a different vector in the same cluster may satisfy every cusp equation. We therefore follow the common kernel through changes of multiplicity.

Wolpert \cite{Wo} studied degeneration in special families. Judge treated cone deformations under spectral hypotheses \cite{JC} and proved limit theorems for eigenvalue branches in degenerating families \cite{JL}. We give the branch bound for the cuspidal paths used here in Section~\ref{sec:5}. A difficulty already appears on two identical pairs of pants. When the seams line up, odd eigenfunctions have zero mean on every cusp. Changing the twist affects modes that must cross the collar, and the first transmitted term can be smaller than every power of the pinched length. The triangle problem of Hillairet and Judge \cite{HJ} concerns generic absence of embedded eigenvalues for a one-cusp Neumann family. Our use of a triangle also requires a Dirichlet branch, a channel of opposite reflection parity at the same energy and a specified corner coefficient.

A contrary conclusion near certain congruence groups is stated in \cite[Corollary~1]{Po}. Section~\ref{sec:comparison} compares the two counting formulas used there and gives an open family on which the proposed sufficient condition for infinite discrete spectrum holds but the discrete spectrum is generically finite.

\subsection{Outline of the proof}
On a finite spectral cluster the missing boundary equations become a rank test. A persistent kernel must survive crossings, even when no choice of eigenvector is analytic in all directions. Sections~2 and~10 continue this condition along arcs. Section~3 describes the corresponding scattering problem.

Pinching a handle lowers the genus. On a sphere, separating three old cusps reduces the number of punctures by two. In both cases the two ends of one shrinking collar share a phase. Sections~4--8 use this constraint to reduce the problem to the four- and five-punctured spheres.

On these spheres the limiting pants themselves have cusp forms. Sections~9--11 show how a moving eigenvalue can approach one of their energies. The decisive step in Section~12 is to take a Fourier coefficient in the twist \emph{before} passing to the limit. A common-root test keeps all boundary equations at one energy, and sectorial uniqueness isolates one direction of transmission. Section~13 detects the resulting harmonic at a cone. Sections~14 and~15 derive a contradiction by testing it on the receiving side, using a second pinching for five cusps. This requires neither simplicity of the initial embedded eigenvalue nor a nonvanishing hypothesis for Rankin--Selberg \(L\)-values.

\subsection{Intermediate results}
Write \(G(g,h)\) for the assertion that \(\mathcal T_{g,h}\setminus\mathcal C_{g,h}\) is residual. We first state the reduction, then the analytic dichotomy that upgrades residual absence to local nullity of the exceptional locus.

\begin{thm}[Reduction to two spheres]\label{thm:A}
The main theorem for all the indicated types is equivalent to
\[
                         G(0,4)\quad\text{and}\quad G(0,5).
\]
For every allowed positive genus, \(G(g-1,h+2)\) implies \(G(g,h)\). For a sphere with \(h\ge6\), \(G(0,4)\) and \(G(0,h-2)\) suffice. In these implications the hypotheses can be replaced by the existence of just one surface without cusp forms in each indicated type.
\end{thm}

\begin{thm}[Dichotomy and prescribed energies]\label{thm:B}
The following assertions hold in the types of the main theorem and also for \((1,1)\), for the trivial character.
\begin{enumerate}

\item Either every metric has some cusp form or the cuspidal locus is meagre and locally Lebesgue null. In the first case every real analytic metric arc has a persistent cuspidal eigenvalue branch, continuable along the arc.
\item For each \emph{prescribed} real number \(\Lambda\), the locus with a cusp form at \(\Lambda\) is closed with empty interior and locally null. This includes \(1/4\). More generally, any prescribed \emph{meagre set} of energies can be avoided on a residual set, and a prescribed null set can be avoided almost everywhere.
\item There is a nonempty open set without cuspidal eigenvalues in \([0,1/4]\). In genera zero and one there are none in that interval at any metric.
\end{enumerate}
\end{thm}

\begin{thm}[Moving eigenvalues on the two spheres]\label{thm:C}
On either base sphere pinch every cuff in a pants decomposition at length \(\ell\) with fixed twists in turns. Every real analytic cuspidal eigenvalue branch continued along this path satisfies
\[
                  \lambda(\ell)=\Lambda-c\ell^2+o(\ell^2),
                  \qquad \Lambda>1/4,\quad c>0 ,
\]
where \(\Lambda\) is a cuspidal eigenvalue of the three-punctured sphere and \(c\) belongs to the finite spectrum in \eqref{eq:21} with sign reversed. If generic absence were to fail on that sphere, one such branch on the aligned path would persist under unrestricted local changes of the metric in the cluster sense of Section~\ref{sec:10}. At every positive length its full eigenspace would fail the rank exclusion \eqref{eq:5} in every direction, including the twists of \eqref{eq:22}.
\end{thm}

Sections~4--8 prove Theorem~A. The proof of Theorem~B is distributed over Sections~2, 4 and~9. Theorem~C follows in Sections~9 and~10. The final contradiction uses the fixed-energy test and the leaf estimate yielding \eqref{eq:18}. It does not require the full expansion of Theorem~\ref{thm:C}. Section~16 gives separate quantitative checks on radial transmission.

\subsection{Foundations and conventions}

We use elementary real and complex analysis (including Fourier series, the implicit function theorem, the identity and argument principles and integration by parts), basic Hilbert space facts (completion, weak subsequences of bounded sequences, projection and representation of bounded functionals), ODE existence and uniqueness, elementary covering spaces and surface topology (cutting, Euler characteristic, classification of orientable surfaces), the hyperbolic plane model, and the Baire theorem. We use weak first derivatives with \(H^1\) norm squared equal to mass plus Dirichlet energy. Here are details of the analytic facts about these spaces needed below.

On a compact smooth region finite charts, partitions of unity and reflection at a straightened boundary reduce compactness in \(L^2\) for a bounded \(H^1\) sequence to a box. After cutoff and periodic extension the squared Fourier tail above frequency \(N\) is \(O(N^{-2})\). The trace on a section is bounded into \(L^2\) by integrating \((|f|^2)'\) in a strip and averaging the other endpoint. This gives convergence of traces in \(L^2\) for sequences converging in \(L^2\) and bounded in \(H^1\). Approximation by smooth functions follows from the same extensions and convolution with cutoffs at increasing distance on complete ends. Matching traces give a weak \(H^1\) function by cancellation of boundary integrals. In an isothermal disk a weak eigenfunction satisfies a Euclidean Poisson equation with smooth coefficient times the function. Applying the Fourier estimate
\(\|v\|_{H^{j+2}}\le C_j(\|\Delta_{\rm eucl}v\|_{H^j}+\|v\|_2)\)
to nested cutoffs, starting with \(H^1\), gives all local derivatives, hence smoothness by Fourier summation and Cauchy--Schwarz. This works also with smooth forcing. The Laplacian is nonnegative. Inner products are linear in the first entry.

In a cusp \(x\bmod 1,\ ds^2=(dx^2+dy^2)/y^2\), the mean satisfies \(-y^2u_0''=\lambda u_0\). For \(n\ne0\),
\[
       u_n''=((2\pi n)^2-\lambda/y^2)u_n .
\]
The decreasing solution is \(e^{-\kappa y}(1+O(1/(\kappa y)))\), \(\kappa=2\pi|n|\), with the differentiated asymptotic. After removing the exponential the integral equation for the factor has constant term 1 and kernel
\(-\lambda(1-e^{-2\kappa(z-y)})/(2\kappa z^2)\) on \(z\ge y\). Its iterates converge uniformly sufficiently far out, also with spectral derivatives on bounded parameter disks. Reduction of order gives the exponentially growing alternative. Normalizing at one sufficiently high section and using the smooth trace there justifies summation, including differentiated tails of analytic branches by interior estimates on a fixed strip. Vanishing on an open set forces an eigenfunction to vanish everywhere. Expand in circles in a hyperbolic disk about a point of the open set. Each coefficient satisfies a second order ODE away from the center, hence vanishes out to the disk edge. Continue by overlapping disks.

\subsection{Geometric families}

For a fixed pants decomposition use positive cuff lengths and real twists measured in turns, lifted by the marking. These parameters range over a connected open product. In local identifications keep sufficiently distant cusp tails isometric. Along a pinching path keep the other parameters fixed. At a shrinking cuff of length \(\ell\) use
\[
 ds^2=dr^2+\ell^2\cosh^2r\,dx^2
      =\frac{dz^2}{\ell^2+z^2}+(\ell^2+z^2)dx^2,
 \qquad z=\ell\sinh r,\qquad |z|\le b .
 \tag{1}\label{eq:1}
\]
Here \(b>0\) is fixed sufficiently small, and \(x\) has period 1. On the compact pieces cut at \(z=\pm b\) the metrics can be made real analytic in \(\ell^2\) down to zero. The limit attaches a cusp \(y=1/|z|\). This holds for several cuffs. The angle identifying the two ends has no effect on the mean.

Here are construction details. The universal cover is the hyperbolic plane since polar coordinates on the exponential plane have metric \(dr^2+\sinh^2r\,d\theta^2\) by the Jacobi equation and a local isometry from a complete plane covers by lifting short geodesic balls. Nonperipheral simple loops straighten to axes. A minimizing sequence meets a fixed compact core and bounded length keeps it in a compact set, so a limit exists and is geodesic by shortening in convex disks. Uniqueness follows from the axis. Crossing axes have alternating endpoints, forcing intersection of the original lifted lines. Thus straightening keeps simple disjoint curves simple and disjoint. In each pant the three joining seams straighten to common perpendiculars or rays to ideal points, determined by their lifted endpoints or boundary lines. The same separation argument gives disjointness, with reflection at a foot to rule out boundary bigons. They cut out two right-angled hexagons with ideal vertices allowed.

In the hyperboloid model the three seam lines of one half have outward unit spacelike normals \(n_i\), with Gram matrix of diagonal 1 and entries \(-\cosh a_k\) for \(i\ne j\), where \(a_k\) is the intervening cuff segment. Indeed the foot on the first of two lines at distance \(a>0\) is \((n_j+\cosh(a)n_i)/\sinh a\). Products of the two feet on one line give the intervening seam length \(d\) by
\[
 \cosh d=\frac{\cosh a_i+\cosh a_j\cosh a_k}{\sinh a_j\sinh a_k}.
\]
Conversely the Gram matrix has negative determinant \(1-\sum\cosh^2a_i-2\prod\cosh a_i\) and positive trace. Its signature is \((-++)\), so the normals exist uniquely up to isometry. Choose their sum future. The feet are on the inner side of the third line by the negative products with its normal. Closing the central region by the perpendiculars gives the half pant. Zero segments give asymptotic seam lines.

The two halves agree since their seam lengths agree, interchanging seams and cuffs in the same formula. At cusps measure signed seam lengths to the same horocycles on both sides. With one cusp at infinity the two cuff lines are semicircles whose radii relative to the horocycle height are determined by the two truncated lengths. Their center separation is then determined by the finite seam length, since its cosh is \((D^2-R_1^2-R_2^2)/(2R_1R_2)\) for separation \(D\). With two cusps put the cuff on a vertical line. The perpendicular rays have radii \(R_1,R_2\) and endpoints \(R_1,R_2\) on the real axis. Horocycle diameters there divided by the respective radii are fixed by the two truncated ray lengths (invert at the endpoint). The signed distance between the horocycles on the joining seam is the log of the squared endpoint separation divided by the product of the diameters, by the same inversion. Thus \((R_2-R_1)^2/(R_1R_2)\) is fixed and so is the cuff segment. Three ideal points determine an ideal triangle. This proves \(a_k=\ell_k/2\) and the gluing description. Integer ambiguity in the rotations is recorded by winding of transverse marked arcs. Lengths and lifted foot displacements vary continuously, as the axes and ideal points are read from holonomy with continuous local lifts of displacement. Conversely the polygons give continuous marked surfaces, as can also be seen from the identifications below.

Choose normals analytically by orthogonalization in a fixed nondegenerate frame for the varying Gram matrix. The Lorentz cross product of the two normals adjacent to a shrinking cuff, multiplied by \(\ell/\sinh(\ell/2)\), has norm squared \(\ell^2\). With appropriate sign, pairing with this vector gives \(z=\ell\sinh r\) on the pant. It extends analytically in \(\ell^2\) to a nonzero null vector. Thus \(z=b\) tends to a horocycle and meets the seams transversally. Formula \eqref{eq:1} follows by normal geodesics with \(x\) measured from a seam. Small disjoint limiting horoballs give the collars claimed above. Fixed cusps can likewise be cut at fixed small circumference.

On the compact polygons use the prescribed collar maps near the ends of each seam. Extend along a seam by arclength and normal distance, interpolating the varying longitudinal displacement. These maps can be taken reflection-equivariant since both end maps intertwine the reflections. In overlaps take normalized future weighted sums of images on the hyperboloid with fixed smooth weights symmetric across the seam. Away from seams use only the prescribed maps near outer edges and interpolate to the identity in the interior. The resulting maps agree with the identity at the reference parameter, are diffeomorphisms for small changes and are analytic in the parameters in every fixed finite smooth norm. Reflection matches the two halves. Twist changes are interpolated in gluing strips. In particular on the unpinched part the metric derivative with respect to \(-\log\ell\) is \(O(\ell^2)\).

Changes of pants coordinates are real analytic. At positive lengths the side pairings, hence the holonomy of each fixed word, are analytic in the polygon parameters. A hyperbolic element has simple fixed points and its length is analytic by the trace formula. The fixed point of a nonidentity parabolic is read from its rank-one eigenline. Common perpendiculars and the feet of rays to the cusps then depend analytically on these data. Signed distances along a cuff give the new twists with locally constant integer choices. This argument uses real analyticity in the two real coordinates of each length and twist pair. We will complexify those parameters locally, without assuming holomorphic dependence on the complex structure of Teichmüller space.

\section{Spectral clusters and the missing boundary equations}\label{sec:2}

Fix sections in exact cusps. Kill the mean beyond each section, retaining all other modes on the entire end. Denote the resulting closed \(L^2\) subspace by \(H_D\), the corresponding \(H^1\) space by \(V_D\). The mean trace at the cut vanishes in \(V_D\). Write \(a,b_0\) for energy and mass. There is compact embedding \(V_D\to H_D\) since for a zero-mean tail above \(Y\)
\[
      \int |u|^2\,dx\,dy/y^2 \le (2\pi Y)^{-2}\int |u_x|^2\,dx\,dy .
\]
Compactly supported tests on either side, with the restriction on the outer means, give density in \(H_D\). The form \(a+b_0\) is coercive. Representing the mass pairing in this form gives a compact positive self-adjoint inverse \(T=(A_D+1)^{-1}\) on \(H_D\). To recall the spectral argument, the maximum of its quadratic form on the unit ball is attained by weak compactness and compactness of \(T\), and variation gives an eigenvector. Repeat on the orthogonal complement. The maxima must tend to zero if infinite by compactness, so the remaining space is in the kernel, which is zero. This proves discreteness with finite multiplicities, and the same construction works with a coercive shift on other compactly embedded form spaces below.

Take one smooth compactly supported test \(\eta_j\) per cusp equal to 1 near its cut, constant in angle there and on the outer side, with disjoint supports. For \(u\) in the operator domain put
\[
             C_j u=a(u,\eta_j)-b_0(A_Du,\eta_j).
 \tag{2}\label{eq:2}
\]
An eigenvector is a genuine cusp form exactly when \(Cu=0\). Indeed subtract from an arbitrary test its outer mean extended inside by its trace times the corresponding inner cutoff. The remainder tests the truncated equation. On the removed part only the inner extension contributes and gives \eqref{eq:2} times the conjugate trace. This proves the full weak equation. Conversely testing the full equation gives \eqref{eq:2} equal to zero. This is precisely the missing normal derivative condition, since the inner mean vanishes at the cut. Its ODE propagates vanishing down the cusp. There is no outgoing resolvent in this test.

With the fixed-tail identifications multiply by the square root of the volume density relative to the reference volume. This unitary identification fixes both spaces. The forms are analytic as bounded maps \(V_D\to V_D^*\), locally uniformly coercive after adding the mass. Their inverses are analytic by the Neumann series. Thus \(T\) is analytic also as a map into \(V_D\). A separated finite group of positive eigenvalues of \(T\) has an analytic projection given by integrating \((z-T)^{-1}/(2\pi i)\) on a surrounding contour. This follows from the eigenbasis at real parameters and the Neumann series nearby. The projection is analytic into \(V_D\) by removing \(I/z\) from the integrand on contours avoiding zero. Project a basis and orthonormalize to obtain an analytic frame. In it let \(A\) be the matrix of \(A_D\) on the group, \(C\) given by \eqref{eq:2}, now both analytic, and let \(d\) be its dimension.

The exact finite condition for some cusp form in this group is
\[
             \operatorname{rank} H<d,\qquad H=(CA^j)_{0\le j<d}
 \tag{3}\label{eq:3}
\]
where the blocks are stacked vertically. The kernel is \(A\)-invariant by Cayley--Hamilton, hence contains an eigenvector if nonzero. The converse follows by taking powers. On each eigenspace one tests \emph{the same vector} in all the rows. Extra truncated eigenvectors at an accidental coincidence are retained until this test.

\subsection{Category, regular patches and continuation}

The cuspidal locus for a closed bounded energy interval is closed. Indeed locally take a slightly larger group enclosing all possible eigenvalues in the interval, with boundaries in spectral gaps. Such groups capture all relevant eigenvalues by norm continuity of the compact inverse and its Neumann series off the spectrum. Take a convergent subsequence of unit coordinate vectors and energies and pass to the limit in the equations. Thus nonmeagreness gives an open set of metrics admitting cusp forms for some integer window \([0,N]\). Locally enlarge the window to a group as above. On a smaller open patch the number of distinct eigenvalues is maximal and constant. Separate them by small contours. Each distinct value is analytic by the trace divided by its multiplicity. On a further patch all restricted \(C\)-ranks are constant (successively choose nonzero maximal minors). At least one eigenblock has nonzero kernel there. Elimination gives local analytic unit cusp sections, and one can choose the block in the original window after shrinking because finitely many closed conditions of membership cover the patch.

On a real analytic arc finite Hermitian matrices have local analytic eigenvalues and frames even at a collision. Here is the one-variable argument. Split distinct eigenvalues by contours and use induction on dimension. At a scalar point subtract the analytic trace average, then divide by the lowest nonvanishing power of the displacement. The resulting value is nonscalar unless the entire germ was scalar. Splitting now reduces the dimension. Among equal analytic germs keep the entire block. If a cuspidal eigenvalue germ persists up to a collision, on a one-sided interval it agrees with one of these germs by analyticity. All maximal column minors of the corresponding boundary map vanish identically across the collision. A kernel section can be continued locally by taking a maximal-rank minor, clearing denominators and dividing out any common zero of the components. Extra rank drops at the collision cause no loss of existence. The same argument selects a germ whenever there are cusp forms throughout an arc in a bounded window, since finitely many proper analytic zero sets cannot cover an interval.

Along compact subarcs no continued germ can escape to infinity. For a mass-normalized branch the differentiated identity in moving forms is
\[
              \dot\lambda=\dot a(u,u)-\lambda\dot b_0(u,u),
 \tag{4}\label{eq:4}
\]
so \(|\dot\lambda|\le K(1+\lambda)\) locally uniformly by the compact metric variation. Integration on a finite cover bounds the value and then its derivative. At a candidate endpoint it therefore has a finite limit, to which the finite collision argument applies. This proves continuation of a value with cusp vectors at each point, without requiring global analytic choices of vectors.

From an open set of metrics admitting cusp forms take a straight line in length and lifted twist coordinates to any given positive-length surface. The preceding argument proves that it too has some cusp form. Conversely if every surface has one, Baire on any arc and continuation give a branch throughout that arc. If some metric has none, each local nonempty finite group has a nonidentically vanishing maximal minor in \eqref{eq:3} on a connected chart, or there would be an open set of metrics admitting cusp forms. To see that a nontrivial real analytic zero set is null, observe that at every zero some derivative of one order lower than the first nonzero derivative vanishes with nonzero gradient. For each multi-index the regular part of the corresponding derivative zero set is covered by countably many real analytic hypersurface patches. There are countably many multi-indices. Take a countable cover for each integer window. This proves the first part of Theorem~\ref{thm:B}. For a prescribed \(\Lambda\) the same proof uses the stacked matrix \((A-\Lambda I,C)\) and continuation of the constant germ. A single metric avoiding that value suffices.

Once generic absence holds, this argument gives the claimed upper dimension bound. It gives a directional statement too. At \emph{any} fixed metric, choose one nontrivial minor for each cluster isolating a single truncated eigenvalue. Exclude the zero sets of their first nonzero homogeneous Taylor terms in the tangent space. These are countably many proper algebraic cones (use a nonzero real or imaginary component). On any real analytic arc with initial velocity outside them, each bounded closed energy window is free of cusp forms for sufficiently small nonzero times. Indeed only finitely many clusters meet a slightly enlarged window near the initial point. On the entire connected arc the exceptional times for that window are locally finite. An interior accumulation would give an identically deficient cluster by the one-variable identity principle, hence a cuspidal branch continuable back to the initial point, a contradiction. The size of the initial interval can depend on the window.

\section{The infinitesimal test at a multiple eigenvalue}\label{sec:3}

\subsection{The outgoing Robin problem}
Let \(L\) denote the full Laplacian in the unitary fixed-tail gauge and fix \(\lambda=1/4+t^2,\ t>0\). The full \(L^2\) eigenspace here is cuspidal because no nontrivial combination of the two oscillating mean powers is square integrable. Use regular Eisenstein channels, with the usual normalization by continuation, or equivalently channels orthogonal to cusp eigenvectors at coincidence. To see the orthogonality, pair a cusp eigenvector with a nearby channel at a different spectral value by Green's formula. Its zero mean cancels both mean terms of the channel at the top boundary, and nonconstant modes decay. Divide by the spectral difference and take the regular limit. The same argument holds at a regular real spectral parameter below threshold when the indicated family exists. Adding arbitrary cusp eigenvectors at just one parameter can destroy the orthogonality.

For completeness one can construct the regular channels locally without a spectral expansion of the continuous part. Allow the inner mean traces to be free, keep only nonconstant modes outside the cuts, and put \(q_j=\sqrt{a_j}\,u_{0,j}\), \(p_j=\sqrt{a_j}\,\partial_{\rm out}u_{0,j}\) at circumference \(a_j\), with outward pointing into the cusp. Denote this form space by \(V\). Its squared norm is the sum of energy and mass on the inner part and the retained modes, with nonconstant traces matched. It embeds compactly by the same tail estimate. Green's equation is \(a(u,v)-\lambda b_0(u,v)=p\cdot\overline{q(v)}\). For mean waves \(e^{(1/2\pm it)r}\) in distance \(r\) from the cut, prescribe the plus coefficient \(c\) in the normalized trace units. The outgoing Robin condition is \(p=(1/2-it)q+2itc\). With this convention the minus wave is outgoing. This equation on \(V\) is a coercive isomorphism plus compact and finite-rank terms. For an identity plus a compact map, approximate the compact map by a finite rank map to error less than one (project onto a finite net of its unit-ball image). Invert the small remainder. The remaining equation is finite dimensional on the range of the finite rank term and the kernel and cokernel dimensions agree. At real \(t>0\) the homogeneous equation has \(q=0\) by imaginary parts and hence precisely the cusp kernel, also for its adjoint. The right side annihilates that kernel. Restrict the form and the tests to the mass-orthogonal complement of the kernel at this fixed frequency. Its inverse exists by the range assertion and remains analytic for nearby spectral parameters by the Neumann series. The kernel eigenvectors have zero traces, so the form cross terms with the kernel vanish for all nearby parameters. Extend by the prescribed powers. This constructs the normalized regular family, unique off the coincidence, and gives orthogonality directly.

Analyticity here is in frequency for a fixed surface. We make no joint regularity assertion for a channel through a moving embedded eigenvalue. When a metric varies we use a fixed kernel complement and keep the remaining finite equations, or work where the whole Robin system is invertible. Complex parameter dependence of weak forms always means complexifying the coefficients with fixed tests. For a bilinear Green identity we replace the test by its conjugate.

\subsection{Variation in a single direction}
Choose an orthonormal basis \(u_1,\ldots,u_m\) of the cusp eigenspace and let \(E_\alpha\) denote the regular channel with unit incident amplitude at cusp \(\alpha\) and zero incident amplitudes elsewhere. For a real tangent \(v\) define
\[
 D(v)_{ij}=\langle L'_v u_j,u_i\rangle,\qquad
 B(v)_{\alpha j}=\langle L'_v u_j,E_\alpha\rangle.
\]
The second pairing is well defined because the variation has compact support in the fixed-tail gauge. We suppress \(v\) when the direction is fixed.

For a differentiable cuspidal branch starting at \(u(0)=\sum_j w_j u_j\), differentiation before projection gives
\[
             (L-\lambda)\dot u=-(L'_v-\dot\lambda)u .
\]
Projection gives \(Dw=\dot\lambda w\). Green's formula with each regular channel gives \(Bw=0\) because \(\dot u\) still has vanishing mean and decaying tails. In particular a differentiable branch has sufficient regularity if differentiable in the form realization with the stated tail control, by the weak equation and local estimates. Since \(D\) is Hermitian, exactly as in \eqref{eq:3},
\[
 \exists w\ne0,\ \mu\in\mathbb R:\ Dw=\mu w,\ Bw=0
 \quad\Longleftrightarrow\quad
 \operatorname{rank}\mathcal O(v)<m,\qquad
 \mathcal O(v)=(BD^j)_{0\le j<m}.
 \tag{5}\label{eq:5}
\]
This equivalence concerns the projected data. Full rank in one genuine direction excludes a differentiable branch there through that cluster. On a patch of persistent cusp sections every tangent must fail this exclusion for the persistent cluster.

In fact \eqref{eq:5} suffices for solving the \emph{linearized inhomogeneous equation} with cuspidal tails at this positive frequency. Put \(f=-(L'_v-\mu)u\), which has zero means on the fixed outer tails since the variation is supported inside the cuts. Its cusp projections vanish by the compressed equation. On \(V\) solve
\[
 a(U,V_1)-\lambda b_0(U,V_1)-(1/2-it)q(U)\cdot\overline{q(V_1)}
                         = b_0(f,V_1)
\]
by the same kernel-complement argument. The regular solution with incident plus amplitudes \(c\) has minus amplitudes \(s(c)=q(E(c))-c\). The map \(c\mapsto s(c)\) is unitary because \(\Im(p(E)\cdot\overline{q(E)})=t(\|c\|^2-\|s(c)\|^2)=0\). Testing by \(E(c)\) and using its conjugated equation gives
\[
             0=\langle f,E(c)\rangle
               =2it\,q(U)\cdot\overline{s(c)} .
\]
Here \(Bw=0\) and channel orthogonality give the first equality, and dropping the outer means does not change this pairing. Thus \(q(U)=0\), and the derivative flux also vanishes. Extend with zero means. The weak equation holds on the whole surface, and the nonconstant inhomogeneous tails decay because a particular solution there is \(\mu\) times the spectral derivative of the decreasing mode with fixed trace, choosing the section high enough. Add a cusp kernel vector for the normalization if necessary. There is still no assertion of an actual nonlinear eigenbranch.

\paragraph{A three-dimensional example.}
Take real \(x,y,z\) and set
\[
 D=\begin{pmatrix}0&x&y\\ x&0&0\\ y&0&z\end{pmatrix},
 \qquad B=\begin{pmatrix}1&0&0\end{pmatrix}.
\]
The rows of \(\mathcal O\) are
\[
      (1,0,0),\qquad (0,x,y),\qquad (x^2+y^2,0,yz).
\]
The determinant is \(xyz\). At \(z=0\), \((0,-y,x)^T\) works whenever \((x,y)\ne0\), and otherwise the entire last plane works. For full rank at nonzero \(z\) one still needs both \(x,y\ne0\). For a false mixed test take \(D(v)=0,\ B(v)=(v_1,v_2)\). Each separate direction has a nonzero kernel even though the two coordinate rows span. In fact the analytic finite family \(A=\lambda I_2,\ C(v)=(v_1,v_2)\) has an invisible vector at every point. A symmetry commuting with the operator and acting trivially on the output kills every nontrivial symmetry component under the output. These facts exclude a rank inference from one width or from stacking different directions.

\subsection{Higher jets with genuine resonances removed}

Use ordinary Taylor coefficients along one analytic arc. In the fixed truncated realization write the coefficient equation as
\[
 (A_{D,0}-\lambda_0)u_n
    =f_n=-\sum_{j=1}^n(A_{D,j}-\lambda_j)u_{n-j}.
 \tag{6}\label{eq:6}
\]
Here the operator coefficients can be read as form maps. Project \(f_n\) off \emph{the entire truncated kernel} at \(\lambda_0\), requiring its component there to vanish. On the complement divide by the nonzero spectral differences, a bounded inverse from the dual form space to the form space since \((1+\nu)/|\nu-\lambda_0|\) is bounded there. Retain a free kernel vector at every order and impose all coefficients of \eqref{eq:2} using \(A_Du=\lambda u\). Lower-order free components cannot be dropped before these equations. At a residual pole there is no division by the pole, and at \(1/4\) there is no assumption that evaluated Eisenstein series span the missing equations. The mean at threshold is \(\sqrt y(c+d\log y)\), hence zero for an \(L^2\) eigenfunction. For \(0<\lambda<1/4\) an \(L^2\) mean can be a nonzero multiple of \(y^{1/2-\sqrt{1/4-\lambda}}\). Equation \eqref{eq:2} imposes the stronger cuspidal condition even at a coincidence with residual spectrum. At zero integration of the energy forces a constant, excluded by cuspidality.

An exact alternative to solving all of \eqref{eq:6} is to form \eqref{eq:3} on the analytic cluster. The first nonzero Taylor coefficient of any full column minor excludes persistence on the arc, since zeros of a nonzero one-variable analytic germ are isolated. If all these germs vanish, the preceding analytic selection argument produces persistence. This uses convergence of the cluster matrices, with no assumption that a chosen formal vector series converges. There is no universal first-order converse even in this representation, as shown by the scalar block \(A=\lambda_0+s,\ C=s^r\) for any \(r\ge2\).

\section{Detection of the small spectrum at one cusp}\label{sec:4}

We need a limiting surface with a stronger property than absence of small cusp forms. Fix \emph{one} designated cusp of any connected type with \(N=2g-2+h\ge1\) pants. There are open sets on which no nonzero \(L^2\) eigenfunction of energy at most \(1/4\) has zero mean at this cusp. We prove this and explain below precisely how openness at the endpoint is used.

\subsection{A gap on the individual pants}

Give all geodesic boundaries very small lengths, allowing cusps. We claim the energy on each pant controls one quarter of the squared distance to constants, strictly for nonconstants, with free boundary. Cut by a smooth regular level of a function constant sufficiently far in the cusps and transverse at the geodesic boundaries. Its relative length is at least the lesser of the two areas. The pant has area \(2\pi\) by doubling the right hexagon (the polygon area formula follows by integrating \(dx\,dy/y^2=d(dx/y)\) along the vertical lines and semicircles, or taking ideal limits). Thus only lengths less than \(\pi\) require proof. Collars from \eqref{eq:1} can all be chosen wider than \(\pi\). Each arc from a boundary then stays in its own half collar and cuts off a disk there with a segment of that boundary. Indeed an embedded arc returning to the same boundary of an annulus separates off a disk, as seen by filling the other end. Each closed curve cuts off a disk or a single-end annulus by the topology of a pant. For these chosen sides the area is at most the length of the cutting curve. For a disk lift to the plane and integrate the divergence of the unit field \(-y\partial_y\), which is 1. For a boundary disk or a geodesic annulus use the field \(\tanh r\,\partial_r\) relative to the bounding line or its cyclic quotient, of divergence 1 and zero normal component there. For a cusp annulus use the first field on the parabolic quotient, truncating at infinity. These lifts exist because the fundamental groups map into the indicated cyclic groups.

To see that these estimates control one sign, sum the indicators of all chosen sides modulo two. Away from the level this equals the indicator of one sign or its complement since both jump across each edge. Hence a whole sign set is covered. Integrate the length inequality on the levels of the square of each positive and negative part \(w\) after subtracting a median. The support has area at most \(\pi\). The level integration identity \(\int\operatorname{length}\{w^2=t\}\,dt=\int 2w|\nabla w|\) follows by taking \(w^2\) as one coordinate on regular patches. To verify that critical values have measure zero, consider a smooth scalar function on a compact two-dimensional chart. Where some second derivative is nonzero the critical set lies locally on a smooth first-derivative zero curve and the one-dimensional critical-value assertion follows by covering intervals of small derivative. Where first and second derivatives vanish, squares of side \(\delta\) give total image length \(O(\delta^{-2}\delta^3)\) by Taylor's formula. Apply the one-dimensional assertion also on the boundary. Thus
\[
                      \int w^2\le 2\int w|\nabla w|\le 2\|w\|_2\|\nabla w\|_2.
\]
To pass to \(H^1\) functions by approximation, note that medians remain bounded by the mass and have convergent subsequences to a median, and the two inequalities can equivalently be added before passing to the limit using \(|u-\mathrm{median}|\). The mean minimizes the squared distance. Equality for a real nonconstant would force the median to equal the mean and \(|\nabla(u-\mathrm{mean})|=|u-\mathrm{mean}|/2\) almost everywhere. Such a function cannot change sign. On almost every coordinate line the absolutely continuous representative satisfies the corresponding differential inequality with a bounded local constant, so is either zero or of one strict sign. Fubini in rectangles and connectedness propagate that sign. This proves strictness, also for complex functions by taking real and imaginary parts.

\subsection{The graph and the specified cusp}

Choose a connected trivalent pants graph with external legs the cusps. Put \(\ell_e=\epsilon w_e\) on its internal edges, with fixed positive weights. Let \(c_i\) be the mean of a function on pant \(i\). By the gap just proved the dimension of the span of \(L^2\) eigenfunctions through \(1/4\) is at most \(N\), since the vector of means is injective there.

For any vector \(d\) make \(J_\epsilon d\) equal to \(d_i\) off the collars and interpolate between \(d_i,d_j\) on each collar linearly in the resistance coordinate \(\int dz/(\ell_e^2+z^2)\). Its energy is
\[
       \sum_{e=ij}\frac{|d_i-d_j|^2}{R_e},\qquad
       R_e=\frac{2}{\ell_e}\arctan(b/\ell_e).
 \tag{7}\label{eq:7}
\]
Its squared mass tends to \(2\pi\sum |d_i|^2\) by bounded convergence in \(z\), since volume is \(dx\,dz\). Thus this \(N\)-space has quotient \(O(\epsilon)\). Even without a min-max theorem any eigenfunction through \(1/4\) has eigenvalue \(O(\epsilon)\). Indeed if its eigenvalue exceeds the maximum trial quotient \(Q<1/4\), the span of it and that trial space has quotient at most \(1/4\). The cross terms of energy minus the eigenvalue times mass with the eigenfunction vanish. This contradicts the strict gap on vectors of zero pant means.

Along a sequence of such normalized eigenfunctions the deviation from the pant means is \(O(\sqrt\epsilon)\) in \(H^1\) by the gap. Pass to a subsequence \(c\to c^*,\ \lambda/\epsilon\to\gamma\). The limiting vector has \(2\pi\sum|c_i^*|^2=1\). On the fixed sections the traces converge to the constants by the strip estimate. Testing against \(J_\epsilon d\), dividing by \(\epsilon\), and using that the flux in each interpolating collar is constant gives
\[
        \sum_{e=ij}w_e(c_i^*-c_j^*)\overline{(d_i-d_j)}
        =2\pi^2\gamma\sum_i c_i^*\bar d_i .
 \tag{8}\label{eq:8}
\]
A zero mean at the specified cusp would give zero at its vertex by the same trace estimate.

For any connected graph one can choose positive weights so that all eigenvalues of its weighted Laplacian are simple and no eigenvector vanishes at the designated vertex. Grow a spanning tree from this root one leaf at a time. At a sufficiently weak attachment the positive simple eigenvalues persist with nonzero root coordinates. The constant remains simple by connectedness, and the other small eigenvector tends up to sign to the vector constant on the old tree and of opposite total sum at the leaf. This follows by taking limits in the eigenvector equation and using orthogonality to constants. Thus it also has nonzero root coordinate. Add the other edges with small positive weights by continuity. Loops contribute zero. This proves the assertion for all sufficiently small \(\epsilon\).

For openness one may vary all cuff weights in a compact small neighborhood of this choice. The limiting argument is uniform there by subsequences, irrespective of twists, and the collars remain wide. This gives the asserted nonempty open sets even for the stronger one-cusp conclusion. For \(N=1\) use the gap directly. This proof does not assume that small residual eigenfunctions have nonzero coefficients at all cusps in general.

\subsection{Genus zero and one}

The small-eigenvalue conclusion in these two genera is classical, as recalled by Mondal~\cite{Mo}. We include the argument for use at threshold.
A nonzero real cusp eigenfunction has a finite nodal graph after adjoining the punctures, with all vertices of degree at least two. At a puncture the first nonzero harmonic in the tail expansion, after removal of its exponential, tends in \(C^1\) in angle to a nonzero sinusoid with simple zeros. Thus the asserted arcs are all the arcs there. At a finite zero use a centered conformal disk, with radial metric density. Each angular harmonic solves
\(f_n''+f_n'/r-n^2f_n/r^2=-V(r)f_n\)
with smooth radial \(V\). The regular solution is \(r^{|n|}(1+O(r^2))\) uniformly in \(n\). To verify the estimate, factor out the power, integrate \((r^{2|n|+1}g')'=-r^{2|n|+1}Vg\) twice starting at 0 and iterate on a small disk. The other solution is singular by reduction of order. On a small fixed circle the regular factors are uniformly bounded away from zero, so the angular series divided by its first power tends in angular \(C^1\) to its first sinusoid. At a zero the constant harmonic vanishes, and the first sinusoid exists by unique continuation. This proves the local description, with only regular arcs on the punctured small disk, and compactness gives finiteness. Mark a vertex on any circle without one.

Each nodal domain must have noncyclic image of its fundamental group if \(\lambda\le1/4\). Otherwise lift it injectively to the plane or the associated cyclic cover and extend its restriction of the eigenfunction by zero. This is \(H^1\) by the zero traces and the graph description (remove the finitely many vertices by logarithmic cutoffs of energy tending to zero). Testing by the restriction gives quotient \(\lambda\). On the plane or parabolic cylinder the divergence-one unit field above gives quotient at least \(1/4\) by integration against \(|u|^2\). Equality would give \(\nabla u=-uX/2\) for the field \(X\), impossible for a nonzero extension vanishing on an open set. The geodesic cylinder has \(X=\tanh r\,\partial_r\) of norm strictly less than one. Thus each face has Euler characteristic at most \(-1\), since a face has boundary and fundamental group of rank at least two. The graph has nonpositive Euler characteristic. Adding the characteristics of the faces and the graph (thicken the graph first) gives \(2-2g<0\), a contradiction for \(g\le1\).

\section{Boundedness of a branch under pinching}\label{sec:5}

We prove the estimate needed at the noncompact end of an analytic arc. Shrink one cuff or several of equal length \(\ell=e^{-s}\) with fixed twist fractions. Let \(\|u\|_2=1\) and \(\lambda(s)>0\) be a continued cuspidal eigenvalue. In \eqref{eq:1} write \(a_r=\ell\cosh r\), and denote the radial and angular energy densities by \(R=|u_r|^2,\ T=|u_x|^2/a_r^2\), integrated with the metric volume. Let \(E_o\) be the exterior energy. Since the volume is fixed in \(z\), \eqref{eq:4} gives
\[
 \lambda'=2\int_{\rm collars}\operatorname{sech}^2 r\,(T-R)+O(\ell^2)\lambda .
\]
The mass derivative outside is absorbed in the error. With
\(K=\ell^2\lambda,\ H=E_o+\int_{\rm collars}(R+\tanh^2 r\,T)\)
this implies
\[
 K'\le -2\ell^2 H+C\ell^2 K .
 \tag{9}\label{eq:9}
\]
Hence \(K\) has a finite limit by an integrating factor and \(\int^\infty\ell^2H\,ds<\infty\).

We show this limit is zero. Suppose it is \(K_*>0\). Then \(\lambda\asymp\ell^{-2}\) and \(K\ge K_*-O(\ell^2)\) by \eqref{eq:9}. We claim
\[
                    \lambda\le C(1+\log\lambda)H .
 \tag{10}\label{eq:10}
\]
Only angular energy on \(|r|<1\) needs a bound. In the \(n\)-th Fourier mode set \(f=\sqrt{a_r}\,u_n\). Direct substitution gives
\[
 f''+Q f=0,\qquad Q=\lambda-1/4-\big((2\pi n/\ell)^2+1/4\big)\operatorname{sech}^2r .
 \tag{11}\label{eq:11}
\]
On \(1<|r|<2\) the integral of \(|f'|^2+\lambda |f|^2\) for any \(n\ne0\) is controlled by a constant times that mode's contribution to \(H\), since \(K\) is bounded and \(|a_r'/a_r|\le1\). For \((2\pi n)^2>K_*\), choose a common \(0<d<1/2\) so that \(-Q\ge c(2\pi n/\ell)^2\) on \(|r|\le2d\) for all these modes and all sufficiently large \(s\). This is possible by discreteness. Multiply \eqref{eq:11} by a cutoff squared times \(\bar f\) and integrate, or use
\[
 \int (|(\chi f)'|^2-Q|\chi f|^2)=\int|\chi' f|^2 .
\]
With \(\chi=1\) on \([-d,d]\) the central angular energy is controlled by the annulus, where \(\tanh^2 r\) is bounded below. For the finitely many nonzero modes with \((2\pi n)^2<K_*\) we have \(Q\asymp\lambda,\ |Q'|\le C\lambda\) on \([-2,2]\). The derivative of \(|f'|^2+Q|f|^2\) is \(Q'|f|^2\), giving the claim for them by integration.

For equality \((2\pi n)^2=K_*\) put \(q_0=Q(0)\ge-C\). For \(D\lambda^{-1/4}\le r\le2\), with fixed large \(D\), we have
\[
 Q\asymp \max(0,q_0)+\lambda r^2,\quad |Q'|\le C\lambda r,\quad |Q''|\le C\lambda .
\]
Set \(p=\sqrt Q,\ d\xi=p\,dr,\ F=p^{1/2} f\). Then \(F_{\xi\xi}+(1+e)F=0\) with \(e=3(p')^2/(4p^4)-p''/(2p^3)\). The integral of \(|e|\,d\xi\) is bounded by
\[
 C\int\left(\lambda Q^{-3/2}+\lambda^2 r^2 Q^{-5/2}\right)\,dr
 \le C\int_{D\lambda^{-1/4}}^2 \frac{dr}{\sqrt\lambda\,r^3}\le C_D .
\]
Thus \(|F|^2+|F_\xi|^2\) varies by at most a constant factor by differentiating it. Choose a point in \([1,2]\) where \(|f'|^2+\lambda|f|^2\) is no larger than its integral \(J\) there. The transformed energy is bounded by \(CJ/\sqrt\lambda\), giving \(\lambda|f|^2\le CJ/r\). If \(q_0\ge\sqrt\lambda\) the argument extends to zero, since substituting \(Q\gtrsim\sqrt\lambda+\lambda r^2\) keeps the error integral bounded on the omitted interval, and \(\lambda|f|^2\le CJ\lambda^{1/4}\) there. Otherwise at \(r=D\lambda^{-1/4}\) we have \(|f|^2+\lambda^{-1/2}|f'|^2\le C_D J\lambda^{-3/4}\) by undoing the substitution. On the omitted interval the variable \(\lambda^{1/4}r\) gives a bounded-coefficient equation on a fixed interval, preserving this bound up to a constant. Reflection covers the other side. Integration now gives \eqref{eq:10}, including the logarithm. It contradicts \eqref{eq:9}, since \(\ell^2H\gtrsim 1/(1+s)\).

Finally, to pass from \(K\to0\) to an actual bound on \(\lambda\), we need
\[
 \int_{\rm collars}\operatorname{sech}^2 r\,T
                  \le C\ell^2(1+\lambda)\lambda .
 \tag{12}\label{eq:12}
\]
For a nonzero mode let \(V_n=(2\pi n/a_r)^2\). Where \(a_r\) is bounded below the estimate is immediate from \(\operatorname{sech}^2r=\ell^2/a_r^2\). In the interior multiply
\(-(a_r u_n')'+a_r V_nu_n=\lambda a_r u_n\)
by \(\chi^2 V_n\bar u_n\), with \(\chi=1\) except in a fixed outer strip on each side, zero near the ends, and bounded derivative. Since \(|V_n'|\le2V_n\), absorption of half the derivative term gives
\(\int\chi^2 V_n^2|u_n|^2 a_r\,dr\le C(1+\lambda)\int V_n|u_n|^2 a_r\,dr\).
Use \(a_r^{-2}\le V_n/(2\pi)^2\) and sum. This proves \eqref{eq:12}. Hence \((\log\lambda)'\le C(\ell^2+K)\). Since \(K\to0\), the right-hand side is eventually less than 1, so \(K=O(e^{-s})\). Now the bound is integrable. The positive \(\lambda\) is bounded and has a limit, by the same integrating factor argument. This proof only used differentiable normalized vectors locally, so analytic crossings in Section~\ref{sec:2} are allowed.

\section{Matching across a shrinking collar}\label{sec:6}

Cut the shrinking collars at \(|z|=b\). Call the cusps created at the limit \emph{new} and the original ones \emph{old}. Use the space \(V\) of Section~\ref{sec:3} on the limiting surface \(Y\), possibly disconnected, cutting all new ends at circumference \(b\) and the old ones at fixed sections. We include both the old and new inner means in the finite boundary equations. Let \(q,p\) have the meanings in Section~\ref{sec:3} and put \(d=p-q/2\). Thus \(d\) is the derivative of the product of the mean and the square root of the circumference, taken toward the cusp. For the actual collar use \(q=\sqrt{a_L}u_0,\ d=\partial_{\rm in}(\sqrt{a_r}u_0)\), where \(L=\operatorname{arsinh}(b/\ell)\) and the derivative points toward the middle. The correction to \(p-q/2\) is \(O(\ell^2)q\) since \(\tanh L=1+O(\ell^2)\). Old \(q,d\) are zero.

\subsection{Control of discarded modes}

For every sequence of cusp eigenfunctions with \(\lambda\) bounded, normalize the sum of squared \(H^1\) norms on the part outside the pinching collars (including old tails) to 1. It is positive by unique continuation. Then all \(q,d\) are bounded, by the trace estimate and the mean ODE on a fixed inner strip, which controls its endpoint derivative by its \(H^1\) norm. There are functions \(U\in V\) equal to the transported eigenfunction on the exterior with
\[
\begin{aligned}
  &\|U\|_V\le C,\qquad q(U)=q+O(e^{-cL}),\\
  &a(U,v)-\lambda b_0(U,v)-(d+q/2)\cdot\overline{q(v)}
                          =O(e^{-cL})\|v\|_V\qquad(v\in V)
\end{aligned}
\tag{13}\label{eq:13}
\]
for some \(c>0\). In this argument \(b\) may be decreased after an upper bound on the energies is known. One is just changing the sections of the same surfaces.

Here are details. Choose \(b\) so that the angular energy on the whole collar for nonconstant modes controls at least \(2(1+\sup\lambda)\) times their mass. Those modes have bounded \(H^1\) norm there by testing their equation against the difference with a bounded extension of the two traces. Such an extension is obtained by reflecting the fixed exterior strips and cutting off within distance one. The form energy minus \(\lambda\) times mass is coercive for the zero-trace difference, proving the bound. On each half collar use inward distance \(\tau=L-|r|\). The circumference relative to \(b e^{-\tau}\) is \(\coth L\,(1+e^{-2L+2\tau})/(1+e^{-2L})\), hence \(1+O(e^{-L})\) up through \(\tau=L/2\). Multiply the nonconstant modes by a smooth cutoff equal to 1 through \(L/3\), zero after \(L/2\), of bounded derivative, and extend by zero on the limiting tail. The commutator in the weak form has integrands of the form \(\chi'(u^\perp \bar v_\tau-u^\perp_\tau\bar v)\). The \(L^2\) norm of each nonconstant factor without derivative on this support gains \(O(e^{-L/3})\) from the angular Poincaré inequality. All coefficient changes on the exterior are \(O(\ell^2)\). The exterior mean flux is exactly the boundary term with the correction just noted. This proves \eqref{eq:13} by using the corresponding cutoff on the test functions.

After a subsequence \(U\) converges weakly in \(V\), strongly in mass and in the traces. The limit solves \eqref{eq:13} with zero error at \(\lambda_*\), the limiting energy. It is nonzero since otherwise testing \eqref{eq:13} by \(U\) gives energy tending to zero, contrary to the normalization. If all new \(q,d\) tend to zero this produces a cusp form on \(Y\) by \eqref{eq:2}. In particular on a limit without cusp forms, the new data have norm bounded away from zero along any such sequence.

Define the meromorphic symmetric matrix \(M(\lambda)\) by \(d=M(\lambda)q\) for prescribed traces on \(Y\). To construct it, lift \(q\) by smooth inner cutoffs and solve the zero-trace equation in \(V_D\) by its eigenbasis. The inverse from \(V_D^*\) to \(V_D\) is meromorphic with at most simple poles since off finitely many modes in a disk it is bounded and analytic by the spectral ratios in \eqref{eq:6} and the resolvent identity. Test the resulting solution on the trace lifts to recover \(p\), and subtract \(q/2\). Symmetry for real regular energies follows by testing solutions against one another and extends by analyticity. Poles are allowed in this construction. From \eqref{eq:13}, near any fixed \(\lambda_*\) and off the poles of the zero-trace inverse, we have
\[
     d=M(\lambda)q+O(e^{-cL}(1+|\lambda-\lambda_*|^{-1}))
 \tag{14}\label{eq:14}
\]
after taking a small enough punctured disk. Indeed subtract the solution for the actual trace of \(U\), apply the inverse on zero traces and recover the flux by the lifts. The trace discrepancy has the same bound after multiplication by \(M\). At the center use \eqref{eq:13} directly. In particular no uniform invertibility through a residual or cuspidal eigenvalue is presumed.

\subsection{The mean across the same collar}

The normalized mean satisfies
\[
              -f''+\tfrac14\operatorname{sech}^2 r\, f=k^2 f,
                 \qquad k^2=\lambda-1/4 .
 \tag{15}\label{eq:15}
\]
Form the sum and difference of the two ends divided by \(\sqrt2\), denoted by subscripts \(+\) and \(-\). The two data pairs \((q_\pm,d_\pm)\) are multiples of \((f_\pm(L),-f_\pm'(L))\) where the initial data of \(f_+, f_-\) at zero are \((1,0),(0,1)\). This holds with any twist by angular averaging.

Three elementary consequences are useful.

\begin{enumerate}
\item If \(\lambda\to\lambda_*<1/4\), write \(\sigma=\sqrt{1/4-\lambda}\). Both mean lines have \(d_\pm/q_\pm\to-\sqrt{1/4-\lambda_*}\), interpreted as slopes. Indeed \(f''=(\sigma^2+\operatorname{sech}^2r/4)f\) has positive increasing solutions on \(r>0\) for either initial condition. Variation of constants against \(\cosh(\sigma r),\sinh(\sigma r)/\sigma\) bounds \(e^{-\sigma r}f\) by a constant via the integrable potential, with strictly positive growing coefficient, uniformly for \(\sigma\) in a compact positive interval here. Differentiation gives the slope. Thus the limit from \eqref{eq:13} extends by square integrable means at the new ends. At the old ones it has zero means.
\item If \(|k|\le C e^{-\delta L}\) for any fixed \(\delta>0\), both slopes are \(-1/L+O(L^{-2})\). At \(k=0\) the two solutions are positive for \(r>0\), convex, and have strictly positive limiting slopes \(b_\pm\). The integral equation \(f=f(0)+rf'(0)+\int_0^r(r-u)(\operatorname{sech}^2u/4-k^2)f(u)\,du\), divided by \(1+r\), gives \(|f|\le C(1+r)\) on \([0,L]\) by iteration and the bound on \(\int_0^L(1+u)(\operatorname{sech}^2 u/4+|k|^2)\,du\). At \(k=0\) this gives \(f=b_\pm r+O(1)\), \(f'=b_\pm+O((1+r)e^{-2r})\). Subtracting the equations gives errors \(O(|k|^2(1+L)^3)\) in value and \(O(|k|^2(1+L)^2)\) in derivative. This proves the assertion. If \(Y\) has no threshold cusp form, such a sequence is impossible. In fact the nonzero limit \(U_*\) in \eqref{eq:13} has \(d_*=0\) and \(q_*\ne0\). Test \eqref{eq:13} against \(U_*\) and subtract the conjugate limit equation tested against \(U\). The result is \(d\cdot\bar q_*=O(e^{-cL}+|k|^2)\). Multiplication by \(L\) contradicts \(q\to q_*\). This also treats threshold solutions with nonzero constant normalized mean on the limit.
\item For \(k\) in a neighborhood of a positive real number or of zero, the large \(L\) expansions are
\[
 \begin{aligned}
 f_j(L)&=\alpha_j(k)e^{ikL}+\beta_j(k)e^{-ikL}+\mathrm{error},\\
 f_j'(L)&=ik(\alpha_j e^{ikL}-\beta_j e^{-ikL})+\mathrm{error}
 \end{aligned}
 \qquad(j=+,-).
 \tag{16}\label{eq:16}
\]
The coefficients are meromorphic on \(|\Im k|<1\), with at most a simple pole at zero, and the two rows \((\alpha_j,\beta_j)\) have nonzero determinant for \(k\ne0\) by the Wronskian. To verify this, use the integral equation with kernel \(\sin(k(r-u))/k\) multiplying the potential, starting with \(\cos(kr)\) or \(\sin(kr)/k\). The bound \(|\sin(kv)/k|\le v e^{|\Im k|v}\) gives \(|f|\le C(1+r)e^{|\Im k|r}\) by the same iteration. Expand the sine into exponentials and extend the two coefficient integrals to infinity. They converge locally uniformly on the strip after multiplication by \(k\). The errors for \(k\) real or \(|\Im k|\le1/8\) on bounded sets are bounded by \(C(1+L)^2e^{-3L/2}(1+|k|^{-1})\) for \(k\ne0\), by retaining the tails of the integrals. For the Wronskian first take real nonzero \(k\) and then continue. There \(\alpha_j,\beta_j\) are conjugate and nonzero.
\end{enumerate}

\section{One old cusp and the common phase}\label{sec:7}

Suppose \(Y\) has no cusp forms, and no nonzero \(L^2\) eigenfunction through \(1/4\) whose means vanish at all old cusps. Consider exactly one pinched curve. Denote the two new ends by 1 and 2. Use \emph{one} old end \(o\). In the matrix of Section~\ref{sec:6} write
\[
   r=(M_{o1},M_{o2}),\qquad v=(-r_2,r_1)^T,\qquad
   S=(M_{ij})_{i,j=1,2}.
\]
All other old values are prescribed zero. Define for a pair \(Q,D\) of new two-vectors
\[
 X_j=ik Q_j-D_j,\qquad Z_j=ik Q_j+D_j \quad(j=+,-),
\quad
 F_k(Q,D)=\beta_+\alpha_- X_+ Z_- -\alpha_+\beta_- X_- Z_+ ,
 \tag{17}\label{eq:17}
\]
where the subscripts again mean normalized sum and difference. Set
\[
                         F(k)=F_k(v,Sv),\qquad \lambda=1/4+k^2 .
\]
This meromorphic scalar tests the \emph{same} mean on the two sides. For exact traveling waves in \eqref{eq:16}, the ratio \(X_j/Z_j\) when defined is \((\alpha_j/\beta_j)e^{2ikL}\) for either parity. The cross multiplication in \eqref{eq:17} is essential, including for a zero component.

\paragraph{Pinching criterion.} If \(F\) is not identically zero on the strip of \eqref{eq:16}, there is no continued cuspidal eigenvalue branch on the full shrinking path.

Indeed by Section~\ref{sec:5} the branch has a finite limit. A limit below \(1/4\) contradicts Section~\ref{sec:6}, part 1, by the assumption at the old cusps. For a limit \(\lambda_*\ge1/4\), take \(k\) nonnegative real or positive imaginary, \(k\to k_*\ge0\). We first show
\[
                       |k-k_*|\le C e^{-\delta L}
 \tag{18}\label{eq:18}
\]
for some \(\delta>0\). Here and below the constants may depend on the limiting energy. We give the details to avoid an invertibility assumption at a coincident eigenvalue.

Work in a punctured small disk and write \(\rho=|k-k_*|\). Every meromorphic coefficient in \eqref{eq:14}, \eqref{eq:16}, \eqref{eq:17} is bounded by \(C\rho^{-N_0}\) for some integer. One entry \(r_i\) and \(F\) are nonzero meromorphic germs, so their inverses have the same kind of bound. The identity principle on the connected strip justifies this assertion for \(F\) at any center. In the next estimates \(P\) denotes a bound \(C\rho^{-N}\), whose exponent can increase finitely often. From \eqref{eq:14} and \(d_o=0\),
\[
 |r q_{\rm new}|\le P e^{-cL},\qquad
 q_{\rm new}=t_0 v+O(Pe^{-cL}),\qquad
 d_{\rm new}=t_0 Sv+O(Pe^{-cL}),\qquad |t_0|\le P .
\]
Indeed divide by the selected entry of \(r\) to solve one equation. The data on the new ends are bounded above and bounded away from zero by \eqref{eq:13}. Each multiple of a column \((f_j(L),-f'_j(L))\) has scalar multiplier bounded by \(C(1+L)e^{|\Im k|L}\) because the inverse fundamental matrix has this bound by the unit Wronskian and the integral estimate in \eqref{eq:16}. Thus using \eqref{eq:16} in \eqref{eq:17} gives
\[
       |F_k(q_{\rm new},d_{\rm new})|\le P e^{-c' L}.
\]
To see this without dividing by small wave coefficients, write the actual data as the leading columns times their multipliers plus errors \(O(Pe^{-c'L})\), substitute the exact zero of the quadratic on the leading columns, and bound the differences by the actual bounded data and the errors. Here \(|\Im k|\le1/8\) eventually and polynomial factors in \(L\) are absorbed by decreasing \(c'>0\). It follows that \(|t_0|^2 |F(k)|\le P e^{-c''L}\). Multiplying by the reciprocal bound and substituting back bounds the norm of all new data by \(P e^{-c'''L}\). Its positive lower bound proves \eqref{eq:18}. At the center itself \eqref{eq:18} already holds.

For \(k_*=0\) this contradicts Section~\ref{sec:6}, part 2. For \(k_*>0\) it fixes the phase up to \(o(1)\) relative to \(e^{2ik_* L}\), which takes every unit value along some sequence of lengths. We spell out the finite obstruction for such phases because it also works for many equal collars.

At a fixed positive \(k_*\), take all solutions on \(Y\) of the limiting weak equations \eqref{eq:13} with old \(q,d=0\), allowing arbitrary new data. The space of data is linear. Green's identity on each solution gives \(\Im(d\cdot\bar q)=0\), hence \(\|X\|=\|Z\|\) in the parity coordinates of \eqref{eq:17} on all the new ends. Consequently \(X=T_0 Z\) for a linear isometry on a subspace of the finite \(Z\)-space. Extend to a unitary by orthonormal bases. A nonzero matched data vector with phase \(\zeta\) must obey
\[
        T_0 Z=\zeta\,\operatorname{diag}(\alpha_j/\beta_j) Z .
 \tag{19}\label{eq:19}
\]
Only finitely many \(\zeta\) work, since the diagonal is unitary. Choose a unit phase outside this list and a sequence \(L\to\infty\) realizing it at \(k_*\). Formula \eqref{eq:18} and \eqref{eq:16} give \eqref{eq:19} in the limit, while \eqref{eq:13} and absence of cusp forms ensure nonzero data. This contradiction proves the criterion. When \(Y\) has cusp forms the same argument for a chosen phase outside the list still forces all limiting data to be zero, so the limiting function is cuspidal.

\section{Realization of the pinching criterion}\label{sec:8}

We give a metric construction ensuring \(F\not\equiv0\). Its witness is evaluated at a negative auxiliary spectral value. It will certify a meromorphic nonidentity, with no claim of a negative Laplace eigenvalue.

First suppose the pinching is nonseparating, so \(Y\) has type \((g-1,h+2)\). By hypothesis and Section~\ref{sec:2}, surfaces of this type without cusp forms are dense. The number \(N=2g-2+h\) of pants is at least two. Arrange a pant containing \(o\) and 1 as a leaf, and put 2 on another pant. This is possible since the remaining connected surface has genus \(g-1\) and \(h+1\) ends counting the attaching boundary, with \(N-1\ge1\) pants. Use the graph construction of Section~\ref{sec:4} rooted at \(o\), with \(\epsilon\) small. For the moment fix the sections of all cusps at a common small circumference \(b\).

At any fixed \(\lambda<0\) the matrix \(M\) of these surfaces tends as \(\epsilon\to0\) to that for the disconnected limiting pants, with all \emph{additional} pinching ends filled by complete \(L^2\) cusps. To check this, for any prescribed trace vector minimize energy plus \(|\lambda|\) times mass on the retained space. Coercivity gives existence and uniqueness by orthogonal projection, and fixed lifts give a uniform bound. On increasing compact subsets of the limiting pants take weak \(H^1\) and strong mass limits, with the traces preserved. The sum of limiting energies and masses is bounded by the same constant by exhaustion. On the additional ends no modes have been removed, so the limits have finite \(H^1\) norm there. Compactly supported zero-trace tests give the limiting equation, and cutoffs at infinity give it for all zero-trace tests. Uniqueness identifies the limit. Testing on fixed compact trace lifts gives convergence of the fluxes. This also proves continuity for changes of the unpinched metric at the chosen value.

In that disconnected limit \(r=(r_1,0)\) and \(S\) is diagonal. We check \(r_1\ne0\) and \(S_{22}^2\ne -k^2\) at some \(k=i\sigma,\ 1/2<\sigma<1\). At \(\lambda=0\) the component with \(o,1\) has just two prescribed means. Its flux matrix \(p(q)\) is positive semidefinite with kernel exactly the constant line \((1,1)\), by the energy identity. Thus its off-diagonal entry is nonzero. On the component with 2, other original cusps if any also have prescribed traces. If there is at least one other, the diagonal flux there at 0 is \emph{positive}, so \(S_{22}(0)=p_{22}(0)-1/2\) need not by itself rule out \(1/2\). The following argument handles both cases.

On any component with at least one prescribed end the zero-trace form has a positive gap even with the additional complete cusps. Indeed a sequence of unit masses and vanishing energies converges on compact sets to a constant forced to be zero by the prescribed trace. Nonconstant tails are controlled by angular energy. For a complete cusp the mean on a tail, after subtracting its boundary value, satisfies \(\int |f|^2e^{-r}dr\le4\int |f'|^2e^{-r}dr\) with \(f(0)=0\), by integration by parts and Cauchy--Schwarz. The boundary value tends to zero, a contradiction. This proves analytic solvability at zero by the inverse series.

For a component with other prescribed ends, shrink the section circumference \(b\) on all prescribed ends, just in this disconnected calculation. For trace 1 in normalized units at 2 and zero at the others the physical boundary value is \(b^{-1/2}\). Interpolate from zero at a fixed inner cusp section of circumference \(b_0>b\) to this value at the cut by a function linear in \(y\), and zero on the rest. Its energy is \(1/(1-b/b_0)\). To get a strict bound below 1, use instead physical value \(t b^{-1/2}\) on the whole core and on all complete ends, and interpolate to the prescribed values on the \(m\) cut ends. At zero energy parameter the trial energy is
\[
                    \frac{(1-t)^2+(m-1)t^2}{1-b/b_0}.
\]
Take \(t=1/m\) and \(b<b_0/m\). Hence \(0<p_{22}(0)<1\) when \(m>1\). If \(m=1\), \(p_{22}(0)=0\) and its derivative in \(\lambda\) is \(-\mathrm{area}(\mathrm{retained\ component})/b\), by differentiating the energy-minus-mass identity at the constant solution of trace 1. Here the retained area is \(2\pi-b\), including the complete ends. Thus \(S_{22}(0)=-1/2\) but \(S_{22}'(0)<0\), whereas \((-\sqrt{1/4-\lambda})'(0)=1\). In all cases choose a sufficiently small negative \(\lambda\) so that the two desired inequalities hold. In the disconnected limit \(v=(0,r_1)^T,\ Sv=S_{22}v\), and
\[
       F(k)=-\frac{r_1^2}{2}\big((ik)^2-S_{22}^2\big)
                    (\beta_+\alpha_- -\alpha_+\beta_-)\ne0
\]
by the Wronskian. Thus \(F\ne0\) at this same witness on the nearby connected metrics.

For separating pinching of a sphere with \(h\ge6\) take components with 3 and \(h-3\) old cusps, respectively, plus one new cusp each. On each choose an old root and the small-spectrum open set of Section~\ref{sec:4}. On the first arrange \(o,1\) on a leaf. The same disconnected-pants construction applies since there is no cross-component term, \(r_2=0\), and the second new cusp lies on a different pant. In each component the old root sees every small eigenfunction, so the joint old traces detect the small spectrum even at coincidences. The hypotheses on the two types give a dense set without cusp forms on each component.

In both constructions we can therefore choose \(Y\) simultaneously in the indicated open sets and without any cusp form. There is a minor section issue since Section~\ref{sec:6} may require a smaller \(b\) after the branch bound. The nonidentity survives moving the new sections out by the same distance \(a\) and leaving old sections fixed. For a pure cusp the normalized mean satisfies \(-f''=k^2 f\), so \(X,Z\) are multiplied by reciprocal nonzero factors \(e^{-ika},e^{ika}\), respectively. More explicitly, away from the discrete Dirichlet spectra, all solutions with zero old values and \(d_o=0\) correspond bijectively by extending or restricting the two mean solutions. The other old fluxes are free. At the negative witness the zero-trace inverse exists for both cuts, the solution space with these constraints is one-dimensional, and the new \(q\) cannot be zero for a nonzero solution. Thus its spanning vector changes only by a nonzero scalar in addition to the free propagation. The cross product \eqref{eq:17} remains nonzero. Old sections can stay fixed since no old collar is being estimated.

Open the two new cusps of this \(Y\) into boundaries of length \(\ell\) and glue with fixed twist in turns as in Section~\ref{sec:1}. This is an actual hyperbolic path in the given type. If the cuspidal locus were nonmeagre, Section~\ref{sec:2} would give a cusp branch throughout that path. Sections~\ref{sec:5}--\ref{sec:7} contradict this. This proves both implications of Theorem~\ref{thm:A}. Induction on \(h\) for spheres and then on genus for all allowed \(h\) proves the equivalence. The excluded once-punctured torus cuts to one pant, for which the placement of the ends on different pants is impossible.

\section{Simultaneous pinching and the first nonzero variation}\label{sec:9}

Pinch \emph{all} cuffs at equal length \(\ell\). Every limiting component is a three-punctured sphere, and every component has at least one new end since the graph is connected and there is at least one cuff (a loop also counts). The following calculation uses genuine curvature \(-1\) deformations. It explains a difficulty with applying the prescribed-value result to moving branches.

\subsection{The conformal part of the opening}

On a new half collar use \(y=\ell^{-1}\arctan(\ell/|z|)\) increasing toward the waist. The metric becomes
\[
                 \ell^2\csc^2(\ell y)(dx^2+dy^2).
\]
Use this identification on all sufficiently deep new ends, interpolating on a fixed compact strip with Section~\ref{sec:1}. With \(p=\ell^2\), the metric on each fixed compact set is \(g_p=g_0+p\,h+O(p^2)\). In this subsection \(h\) denotes a tensor. On a new end \(h=(y^2/3)g_0\), on an old one \(h=0\). There is a real vector field \(W\) and a function \(H_0\) on the limiting pant such that
\[
            h=2H_0g_0+\mathcal L_Wg_0,\qquad
            (\Delta+2)H_0=0,\qquad H_0>0 .
 \tag{20}\label{eq:20}
\]

We supply the conformal argument. Fill each end by the coordinate \(e^{2\pi i(x+iy)}\), using the oriented cusp chart. The resulting Riemann surface is a topological sphere. To see it has a global sphere coordinate, equip it with a smooth conformal metric using a finite partition of unity. Near a chosen point cut off \(\Re(1/z)\) to a small disk. Its ordinary Laplacian away from the point is smooth, supported in an annulus, with integral zero by the zero circular total flux of the dipole. Subtract a smooth solution of this Poisson equation on the compact sphere. Such a solution exists on the mean-zero space by the energy inner product since compactness proves coercivity there by contradiction with a mean-zero constant of unit norm, and the local regularity proof at the start applies. The resulting harmonic function on the complement of the point has a harmonic conjugate since the complement is simply connected (integrate the closed conjugate differential). The meromorphic function so obtained has just one simple pole. Applying the argument principle to the function minus any finite value gives exactly one preimage with multiplicity, since the integrals along the paired edges of a triangulation cancel. This gives a global complex coordinate.

Take one filled point at infinity. In the sphere coordinate \(z\) write \(g_0=\rho^2|dz|^2\), and write the real field \(W\) by its complex component \(w=W^x+iW^y\). Matching the trace-free parts of \(h,\mathcal L_Wg_0\) is the scalar equation
\[
         \partial_{\bar z} w=(h_{xx}-h_{yy}+2i h_{xy})/(4\rho^2).
\]
The right side \(b_1\) is smoothly supported off the filled points. A solution is \(\int b_1(\xi)/(\pi(z-\xi))\,dA(\xi)\), by integration by parts off a small disk and passage to its boundary. Smoothness follows by shifting differentiation to \(b_1\). This field is holomorphic at the punctures, including infinity where its component is \(-z^{-2}w\) in the inverse coordinate. Add a polynomial of degree at most two to make the field zero at all three points by interpolation. The quadratic coefficient fixes the value at infinity and the two remaining coefficients interpolate at the finite points. Thus in each cusp \(W\) has bounded coordinate components with constant leading term and exponentially decreasing derivatives. The remaining tensor is \(2H_0g_0\), with \(H_0=y^2/6+O(1/y)\) at new ends and \(O(1/y)\) at old ends, by taking the trace.

The Lie derivative has zero curvature variation since the curvature is constant. In an isothermal chart \(K=-\rho^{-2}\Delta_{\rm eucl}\log\rho\), so conformal differentiation gives \((\Delta+2)H_0=0\). A negative minimum would occur in the interior and contradict this equation. If there is a zero, its nonnegative circular averages there solve the radial equation with zero initial value and derivative and hence vanish (integrate the radial equation twice as in Section~\ref{sec:4}). This propagates vanishing, contrary to the new ends. This proves \eqref{eq:20}.

\subsection{Testing a limiting cusp vector}

Suppose along a sequence \(\lambda\to\Lambda>1/4\) the normalized functions of \eqref{eq:13} limit to a nonzero cuspidal vector \(w\) on the union of pants. For \emph{every} cusp eigenfunction \(\psi\) there at \(\Lambda\) we have, after passing to a subsequence,
\[
 \lambda-\Lambda=O(\ell^2),\qquad
 \mu\langle w,\psi\rangle=-2\Lambda\langle H_0w,\psi\rangle,
 \qquad \mu=\lim \frac{\,\lambda-\Lambda\,}{\ell^2}<0 .
 \tag{21}\label{eq:21}
\]
The sign comes from the conformal mass variation in dimension two.

To justify passing to this jet, cut off on each new end between \(y=L^2\) and \(2L^2\) with first derivative \(O(L^{-2})\). Use \(\chi\psi\) in the moving eigen-equation and \(\chi u\) in the limiting one, with the latter equation conjugated. These tests vanish well before the seam. On the cutoff strip the commutator from the unperturbed form is \(o(\ell^2)\) by exponential decay of \(\psi\). Here are bounds ensuring uniformity. The nonconstant parts have bounded energy and mass by Section~\ref{sec:6} and the uniform metric comparison through \(2L^2\). The mean and its first distance derivative are bounded by \(C e^{C\tau}\) from the fixed section by the bounded-coefficient mean equation. Through \(2L^2\), \(\tau\le C+\log y\), so the bound grows only polynomially in \(y\). The same estimates allow testing on old complete tails by exhaustion. On compact sets the identifications converge smoothly and the weak \(H^1\), strong mass limit is \(w\). In particular the actual new means omitted from \(U\) tend to zero on every fixed strip by the mean ODE and convergence of both initial data to zero. On the new tails the conformal energy is unchanged and the relative mass factor is \(1+p y^2/3+O(p^2 y^4)\) uniformly through the cutoff. Hence the errors after dividing the form differences by \(p\) tend to zero, first on compact sets and then by the exponential estimates in the tails. Subtraction yields
\[
  (\lambda-\Lambda)\langle u,\chi\psi\rangle_{g_0}
          =p\{a'_h(w,\psi)-\Lambda b'_h(w,\psi)+o(1)\}.
\]
The inner product on the left tends to \(\langle w,\psi\rangle\). To remove the Lie derivative from the braces, change variables by a compactly supported flow, differentiate and use both eigen-equations on the differentiated arguments. Approximate \(W\) by cutting it off in the tails, where the omitted integrals vanish by decay. In dimension two the conformal energy derivative vanishes and the mass derivative is \(2\langle H_0w,\psi\rangle\). Taking \(\psi=w\) proves convergence of the quotient and strict negativity, and then all the identities in \eqref{eq:21}. This is an eigenproblem on the entire limiting eigenspace.

\subsection{Consequences}

For \(\Lambda\le1/4\) the open set of Section~\ref{sec:4} already rules out persistence of that prescribed eigenvalue. For a prescribed \(\Lambda>1/4\) put \(k_*=\sqrt{\Lambda-1/4}\). Choose an equal-cuff shrinking sequence with \(e^{2ik_*L}\) outside the finite forbidden phase list of \eqref{eq:19}, fixed throughout the sequence. If every metric had an eigenfunction of this value, \eqref{eq:13} and \eqref{eq:19} would give a nonzero limiting cusp vector, even if the limiting eigenspace were multiple. Now \eqref{eq:21} would give a strictly negative shift for a constant eigenvalue. Hence some metric avoids the prescribed value. This includes the once-punctured torus. Its single pant has two new ends paired to form a loop, so the phase test and the strict sign of the compression still apply. Section~\ref{sec:2} now gives the fixed-value assertion of Theorem~\ref{thm:B}. The extension to sets of energies is proved below.

For clarity we can force a \emph{moving} branch on either base sphere into \eqref{eq:21} along subsequences. Use the single edge for four cusps and the chain of three pants for five. Each edge has a leaf with two old cusps. Genus zero excludes energies at or below \(1/4\). By Section~\ref{sec:5} a continued branch has a finite limit \(\Lambda\ge1/4\). On a leaf the limiting matrix has a nonidentically zero entry from its new cusp to an old one. Indeed at \(\lambda=0\) the flux matrix has just the constant kernel, and the two old entries in that column cannot both vanish by the zero total flux and positive diagonal. Select one nonzero germ on each leaf by meromorphic continuation. Off the center \(\Lambda\), \eqref{eq:14} and \(d_o=0\) give
\[
 |q_{\rm leaf}|+|d_{\rm leaf}|
       \le C|\lambda-\Lambda|^{-N_1} e^{-cL}
\]
for some \(N_1\). All other data on a leaf are zero. Transfer through \eqref{eq:15} bounds the other endpoint by this bound times \(C(1+L)^2\), since \(k\) is real and the integral estimates of Section~\ref{sec:6} apply to the fundamental matrix and its inverse. These leaves account for every edge, so \emph{all} traces and fluxes obey the bound with a smaller \(c>0\). Solving the zero-trace equation as in \eqref{eq:14} then bounds \(\|U\|_V\) by the same expression with a possibly larger exponent. Since \(\|U\|_V\) is bounded below, \(|\lambda-\Lambda|\le C e^{-\delta L}\), including trivially the points of equality with \(\Lambda\). At threshold Section~\ref{sec:6}, part 2 would force a threshold cusp form on some pant, impossible by Section~\ref{sec:4}. Thus \(k_*>0\) and along any sequence with fixed limiting phase outside \eqref{eq:19} there is a subsequence giving a nonzero limiting cusp vector and \eqref{eq:21}. In particular the limiting value must be a cusp eigenvalue of the three-punctured sphere. This does not rule out its negative shift.

In fact on each such continued branch the quotient in \eqref{eq:21} has a \emph{single strictly negative limit along the entire pinching path}. Write \(s=-\log\ell,\ B_0(s)=e^{2s}(\Lambda-\lambda(s))\). By \eqref{eq:12} with bounded energy and \eqref{eq:4}, \(\lambda'(s)\le C e^{-2s}\). Integration to infinity gives \(B_0(s)\le C/2\), and
\[
                          B_0'(s)\ge 2B_0(s)-C .
\]
The possible subsequential values at limiting phases outside the finite list lie in the finite positive spectrum \(T\) of the compression of \(2\Lambda H_0\) to the limiting cusp eigenspace, by \eqref{eq:21}. The quotient is bounded on each sequence at a chosen good phase, since every subsequence has a further subsequence as in \eqref{eq:21}. Such a phase recurs with bounded gaps in \(s\), as \(L(s)=\operatorname{arsinh}(b_{\rm cut}e^s)\) has derivative tending to 1 for fixed section \(b_{\rm cut}>0\). Integrating the differential inequality forward from these points gives a uniform lower bound on \(B_0(s)\), hence \(B_0'(s)\ge-C_1\) for some \(C_1>0\).

If its liminf and limsup differed, choose a closed nondegenerate subinterval \([a_1,a_2]\) strictly between them and disjoint from \(T\). Arbitrarily far out there would be downward passages from \(a_2\) to \(a_1\) staying in that interval. Each lasts at least \((a_2-a_1)/C_1\). Take a subsequence for which the starting phases converge and move forward by a fixed time strictly between zero and that duration bound. The limiting phase is multiplied by the exponential of \(2ik_*\) times this time, so it can be chosen outside the finite list. This contradicts \eqref{eq:21}. Thus \(B_0(s)\) converges and its limit belongs to \(T\). This conclusion concerns the eigenvalue. It does not assert uniform convergence of normalized eigenfunctions at the exceptional phases.

\subsection{Why there is a genuine obstruction at the limiting pants}

The doubled ideal triangle has a reflection \(J\) interchanging the halves and fixing all three ends. On each cusp it reverses the angular coordinate up to translation. Odd functions have zero means. The odd \(H^1\) embedding into odd \(L^2\) is compact by the tail estimate of Section~\ref{sec:2}, and the space is infinite dimensional by antisymmetrizing functions supported inside a half. The compact inverse argument therefore gives infinitely many odd eigenvectors. Their equations hold also on even tests by symmetry, so they are genuine cusp forms. On each pant \eqref{eq:20} has reflection-invariant \(H_0\), since the new ends are individually fixed and the difference with the reflected solution tends to zero at every end and satisfies the same equation, hence is zero by the minimum argument for both signs. Consequently the compression in \eqref{eq:21} preserves odd subspaces and has eigenvectors there. The mean channels at the pant are even by the regular construction of Section~\ref{sec:3}. Pairing \(H_0w\) for odd \(w\) with any such channel gives zero. Thus neither the signed shift nor these first conformal channel moments eliminate every candidate.

With twists aligned so seam reflections agree, the actual glued surfaces also carry such a reflection fixing each cusp, and the same compactness argument supplies cusp forms along that family. In cuff coordinates choose the seam foot at \(x=0\), so reflection is \(x\mapsto-x\) and a zero-shift gluing intertwines it. With all twists zero, the \(m\) positive lengths vary freely. This embeds an \(m\)-dimensional submanifold in \(\mathcal C_{g,h}\), proving the lower dimension bound. Unrestricted twists affect the nonconstant modes transmitted across a long neck. The errors estimated in \eqref{eq:13} cannot be discarded when the leading moment is zero.

\subsection{Generic spectral values and the common kernel}

The prescribed-value conclusion has an extension. For any \emph{meagre} \(S\subset\mathbb R\), the set of metrics with a cusp eigenvalue in \(S\) is meagre. For any Lebesgue null \(S\) it is locally null. At a residual set of full local measure, every cusp eigenspace that occurs is locally an analytic bundle, its eigenvalue has nonzero differential, and for \(\lambda>1/4\) at such a point
\[
                 D(v)=d\lambda(v)I,\qquad B(v)=0
                 \quad\text{for every tangent }v .
\]
These simultaneous identities concern regular points only. At collisions one still needs the test on the whole cluster.

To prove the claims, locally enclose each integer window in a finite group as in Section~\ref{sec:2}. The number of distinct eigenvalues of \(A\) is the dimension of the span of \(I,A,\ldots,A^{d-1}\), by diagonalization and the Vandermonde determinant. Outside a proper analytic zero set of minors on a connected chart that dimension is maximal. Locally split the groups there and delete the proper analytic rank-drop sets of the restricted boundary maps, using countably many small charts. The exceptional sets are meagre and null by Section~\ref{sec:2}. The remaining persistent eigenvalues have analytic cusp frames spanning the entire cusp kernel of each eigenvalue, and none can be constant on an open set by Theorem~\ref{thm:B}. Delete also the critical sets, again meagre and null by analyticity. In local coordinates each such value is now a coordinate by the implicit function theorem. Its inverse image of a meagre set is meagre by taking products with open boxes, and its inverse image of a null set is null by Fubini and local smooth coordinate changes. Take the countable union over windows and charts. Differentiating the frame one vector at a time proves the displayed identities. If there is a persistent patch, its eigenvalues on a regular subpatch sweep out an interval.

\section{Persistence under transverse twists}\label{sec:10}

It matters whether the branch obtained by varying lengths is still a candidate for persistence under twists. A symmetry branch seen on a lower-dimensional family by itself need not have this property. The following selection argument resolves that issue.

Call a value at a point \emph{persistent in a neighborhood} if the cluster isolating that one value of the truncated operator satisfies \eqref{eq:3} identically in a full parameter neighborhood. This property does not require analyticity of an individual eigenvector in several variables. It is independent of the cuts. Indeed it means every nearby metric has some cusp form with value in a small isolating interval. Shrinking the interval preserves this statement after shrinking the neighborhood, by separation of the finitely many eigenvalues. Conversely such intervals give the matrix condition.

If the cuspidal locus is nonmeagre, at \emph{every} metric some value is persistent in a neighborhood. Otherwise for each of countably many isolated values take one full column minor with a nonzero Taylor term. In the tangent space choose a direction avoiding the zeros of all the lowest nonzero homogeneous polynomials (use a real or imaginary part). On the straight arc in that direction no cuspidal value can persist through this point. This contradicts Section~\ref{sec:2}. In particular it would suffice to eliminate every cluster at a single metric, allowing a different individual direction or a different finite order for each cluster.

Moreover, along any regular real analytic length path starting at such a value the continued eigenvalue can be taken persistent in a neighborhood at \emph{every} point. We give the argument at a crossing. In local coordinates \((t,z)\) with path \(z=0\), isolate the entire collision group and form \eqref{eq:3}. Let \(r\) be the maximal rank of \(H\) on the connected neighborhood and \(d\) the group dimension. On a dense open set of rank \(r\), the coefficient
\[
   P(X;t,z)=[s^{d-r}]\det\big(H^*H+s(XI-A)\big)
\]
equals the product of the positive eigenvalues of \(H^*H\) times the characteristic polynomial of \(A\) restricted to \(\ker H\). This follows by splitting off the kernel, which reduces \(A\). In particular the leading coefficient \(D_0\) in \(X\) is nonzero there. All coefficients are real analytic in the real parameters, and bounded in absolute value by a constant times \(D_0\) locally by the bounded eigenvalues, also by continuity off the dense set.

On each side of the collision distinct analytic eigenvalue germs on the path are separated, after shrinking. For a given such germ its group either is persistent in a neighborhood on that entire side or nowhere on that side. Indeed one uses overlapping isolating contours and the identity principle for the full-parameter minors. For the initially selected value at a regular part of the path this property holds on an interval. If the starting point itself is a collision, the entire cluster has deficient rank on a neighborhood and at least one separated group on each side must have that property since a finite union of proper analytic zero sets cannot cover an open set.

Take a fixed transverse line \(z=\tau e\) where the first nonidentically zero coefficient of \(D_0(t,\tau e)\) in \(\tau\) exists as an analytic function of \(t\), say of order \(j\). Such a line exists by the power series, allowing \(j=0\). The lower coefficients of \(P\) vanish by the bound above. Except at isolated \(t\), the polynomial \([\tau^j]P\) divided by \([\tau^j]D_0\) is the limit of the monic kernel characteristic polynomial along this line. Its roots in each separated group at that \(t\) are exactly the group's value repeated the generic kernel dimension there. Indeed on rank-maximal nearby points the kernel splits as the direct sum of its intersections with the separated groups by spectral projections that are polynomials in \(A\). The generic dimensions are attained simultaneously on a dense open set and their sum is minimal, so each is minimal whenever the sum is. Thus the continued analytic value \(\lambda(t)\) on the incoming side satisfies
\[
              ([\tau^j]P)(\lambda(t);t)=0
\]
identically there, hence across the crossing. On the outgoing side its isolated group must have positive generic kernel dimension, proving persistence in a neighborhood there as well. At the crossing the full cluster has the property by analyticity. This proves the selection assertion using the finite-energy continuation of Section~\ref{sec:2} on compact subarcs. When starting at a collision only one outgoing side is needed for pinching.

Consequently, if either base sphere failed the conjecture, on the equal-length \emph{aligned} pinching path there would be a branch satisfying Section~\ref{sec:9} and failing every single-direction exclusion \eqref{eq:5} at every positive length. To see the latter, take an arc tangent to the direction at that point and apply the analytic selection argument of Section~\ref{sec:2} in the persistent cluster, all of whose vectors at the center have the same energy. The initial vector is allowed to depend on the direction.

\subsection{An exact Fourier formula}

At a positive length use a collar in \eqref{eq:1} with conformal coordinate \(s\in[0,d]\), \(ds=dz/(\ell^2+z^2)\), \(d=2\arctan(b/\ell)/\ell\). The metric is \(a^2(dx^2+ds^2)\) with \(a^2=\ell^2+z^2\). Increase the gluing angle in turns by \(\theta\), with identification \(x\mapsto x+\theta\chi(s)\) where \(\chi=0,1\) near the two ends respectively. The pullback metric on the strip is \(a^2((dx+\theta\chi' ds)^2+ds^2)\), with unchanged mass. This really is a twist, as locally the shear is a change of coordinates and the two exterior pieces attach with relative translation \(\theta\).

For a cusp eigenfunction \(u\) and a cusp eigenfunction or regular channel \(v\) at the same energy, differentiation gives the entry
\[
       -\int_0^d \chi'(s)\int_0^1(u_x\bar v_s+u_s\bar v_x)\,dx\,ds .
\]
With Fourier coefficients in the \emph{same} \(x\) coordinate at both ends it equals
\[
 -\sum_{n\ne0}2\pi i n\,
 \frac{u_n(0)\overline{v_n(d)}-u_n(d)\overline{v_n(0)}}{S_n(d)} ,
 \quad
 S_n''=((2\pi n)^2-\lambda a^2)S_n,\quad S_n(0)=0,\ S_n'(0)=1 .
 \tag{22}\label{eq:22}
\]
In fact the Fourier integrand is \(2\pi i n\) times a constant Wronskian, which can be read at the endpoints by the fundamental matrix of determinant one. If \(S_n(d)=0\) use the Wronskian itself. Smoothness on the compact strip permits termwise integration. These are simultaneously the entries for \(D\) and \(B\), with the same sign convention for the twist.

For bounded energies take \(b\) small enough and \(\ell\) sufficiently small. Writing \(\kappa=2\pi|n|\) we have
\[
 1-e^{-2\kappa d}-\lambda b/\kappa
        \le 2\kappa e^{-\kappa d}S_n(d)\le 1-e^{-2\kappa d}.
 \tag{23}\label{eq:23}
\]
The coefficient of \(S_n\) in its ODE is positive, so \(0<S_n(s)\le\sinh(\kappa s)/\kappa\) for \(s>0\) by variation of constants. Insert this upper bound in the subtracted integral with kernel \(\sinh(\kappa(d-s))/\kappa\), using \(\int_0^d a^2\,ds=2b\). This gives \eqref{eq:23} uniformly. In particular the left side can be kept above \(1/2\).

A concrete sufficient exclusion for a simple aligned eigenvalue is the following. Suppose along a sequence the sum of the two numerators of \eqref{eq:22} \emph{weighted by} \(2\pi i n\) for \(n=\pm n_0\) has modulus at least \(\eta>0\) for some channel, the lower pairs vanish, and the four traces have bounded \(L^2\) norms. Then \eqref{eq:23} gives a leading term of size at least \(2\kappa_0\eta e^{-\kappa_0 d}\), while Cauchy--Schwarz bounds the rest by a constant times \(\sup_{n>n_0} n^2 e^{-2\pi n d}\). Hence that branch cannot be persistent in a neighborhood at those points for sufficiently large \(d\). The formula also specifies precisely where this test can fail. For example if both functions are even under the aligned reflection, the pairs cancel. For an odd input and even output they can add, but these real-axis estimates give no such lower bound. At multiplicity greater than one even such a lower bound on an entry does not give \eqref{eq:5} full rank.

\section{What a real twist can detect}\label{sec:11}

A real twist couples the two signs of the Fourier index. Suppose that reflection makes the contributions of the two orientations equal in magnitude and opposite in sign at alignment. The algebraic model \(q_+^n-q_-^n\) then vanishes on the diagonal for every \(n>0\), although its positive angular harmonic is nonzero. For a multiple eigenvalue there is a second issue. Different boundary rows might vanish at different energies. For instance \(X-1\) and \(X+1\) each vanish at a root of \((X-1)^2(X+1)^2\), but never at the same root. Section~12 applies angular extraction to a common-root condition for the entire cluster.

The companion script \texttt{verify.py} checks the determinant in Section~3 at 125 integer triples and symbolically, the failure of the mixed-direction test, and the agreement of the rank test with separate eigenspace kernels on 100 rational clusters. It also checks higher-order examples, the generic kernel polynomial at a crossing, rooted graph examples, the flux trial numerator, the collar conjugation, the oscillatory substitution, the conformal coefficient, elimination and invariance of the common phase, the disconnected example, and the twist Wronskian and parity identities. These finite calculations do not compute a Maass form or certify ranks at actual metrics.

\section{Oriented transmission in a complex length sector}\label{sec:12}

The preceding sections stop at a coupling which is smaller than every power of the pinched length. Here is a continuation argument for that coupling. We give the details because simply continuing an asymptotic expansion in the squared length would miss the coupling completely.

We use one separating neck, with an ordinary two-old-cusp pant \(P\) on the left. On the right put another copy of \(P\), or a four-ended sphere \(Y\) with three old cusps. In either component the fourth or third end to be sewn will be called the port. For now suppose that in the second case the complete \(Y\) has no cusp forms. Keep its other length and twist fixed. Work on a branch persistent in a neighborhood from Section~\ref{sec:10}, with the sewing twist zero. Such a branch, if required by nonmeagreness, tends to a pant cusp energy \(\Lambda=1/4+k_*^2,\ k_*>0\). Indeed the single leaf estimate after \eqref{eq:21} already controls both ends of the only collar, and \eqref{eq:13} applies to the two components. The good-phase limit is cuspidal and hence supported on the pants, since the complete \(Y\), when present, has no cusp forms. Threshold is excluded by Section~\ref{sec:6}, part 2. In particular \eqref{eq:18} holds. In the two-copy case use identical oriented coordinates on the two copies with gluing \(x_R=\theta-x_L\). There are commuting symmetries interchanging copies by the identity in these coordinates and translating both cuffs by half a turn (the orientation-preserving old-end interchange of a pant). These act on every sewing. Work in a fixed pair of signs \(\epsilon,\delta\), respectively. One pair suffices along an incoming branch. This follows either by applying Sections 2 and 10 in each symmetry space, or by the finite union argument for analytic minors there. The interchanges are defined throughout the length and twist chart, with equivariant identifications obtained by sharing the twist equally. To be explicit, choose equal old cuts and trivialize a change of angle by adding half its increment to each cuff coordinate near the join, fading to zero on the two outer strips by identical cutoffs. The maps commute with both involutions in the varying surfaces. If the full exceptional set is nonmeagre one sign sector is nonmeagre. Continuing its patch along straight arcs shows that sector occurs at every metric, so the sector version of Section~\ref{sec:10} applies. In particular the good-phase limit in Section~\ref{sec:7} stays in this sector by equivariance. The limiting cusp space in this sector is the pant space of half-turn sign \(\delta\), with the other copy specified by \(\epsilon\). Only \(n\) with \((-1)^n=\delta\) occur at the port.

\subsection{Keeping one orientation of transmission}\label{sec:12.1}

The parameter continuation will apply only to the factors left after the two transmission exponentials have been separated. The transmission itself is flat at real pinching. The direct solution below is chosen on a tilted ray so that its coefficient estimates hold on both sides of that pinching ray.

Put \(a=-i\ell,\ T=\pi/\ell,\ \kappa=2\pi |n|\). Use the conformal \(y\) of Section~\ref{sec:9} from each side, cutting at fixed \(y=H\), sufficiently large. The full collar extends between \(H\) and \(T-H\). On the truncated cores the metrics are analytic in \(-a^2\). For small \emph{positive} \(a\) their continuation, with the ends
\[
                 (a/\sinh ay)^2(dx^2+dy^2),\qquad H\le y<\infty ,
\]
gives instead cones of total angle \(a\). Here and below regular at a cone means finite energy, so the mean has no linear term in \(y\) at infinity. To check the geometry, the relevant seam normals of Section~\ref{sec:1} now have product \(-\cos(a/2)\). Their planes meet at angle \(a/2\), and their normalized cross product gives distance \(\rho\) from the intersection via \(z=a\cosh\rho\). The same cut is \(z=a\coth(aH)\). On the compact truncation the polygons and the identifications in Section~\ref{sec:1} still work by transversality. Doubling at the rays gives the stated cone, since \(a\sinh\rho=a/\sinh(ay)\). This construction is uniform when the other cuff also tends to zero, using disjoint truncations. We will use large angles only on the single doubled triangle, where the triangle with two ideal vertices exists up to \(a=2\pi\).

For \(n\ne0\) let \(f\) be the recessive solution of
\[
          f''=(\kappa^2-\lambda V_a)f,\qquad V_a(y)=a^2/\sinh^2(ay)
          \tag{24}\label{eq:24}
\]
with \(f(H)=1\), on the real ray for real positive \(a\). Write \(D=f'(H)\) and \(g(y)=f(e^{i\pi}y)\), continuing around zero through the upper half-plane. Only \(g(H),g'(H)\) are needed. For \(a=-i\ell\) we have the exact opposite-end data
\[
                 f(T-y)=e^{-\kappa T}g(y) .                 \tag{25}\label{eq:25}
\]
Here \(f\) at imaginary \(a\) is specified by continuation in the parameter, as justified below. Thus one can use \(f(y)\) and \(f(T-y)\) as the two solutions, with unit direct traces and small opposite traces. The coefficient of the opposite solution in the flux after removing the direct flux is
\[
                 W_n=g'(H)-Dg(H).
\]
For real \(a>0,\ k>0,\ \lambda=1/4+k^2\), this is nonzero. Indeed the two independent solutions at \(y=0\) are \(y^{1/2\pm ik}\) times even analytic factors starting at 1. The real nonzero \(f\) has both coefficients nonzero by conjugacy. The two multipliers under half rotation differ. The asserted expansions follow by substitution, since the divisors for the \(2j\)-th coefficient are \(2j(2j\pm2ik)\), and convergence follows by majorizing the coefficient convolution by a geometric series on a smaller disk.

Here are precise analytic estimates used in this continuation. A bounded holomorphic family \(F(a)\), possibly operator-valued, will be said to have factorial remainders if, on a sector
\[
              0<|a|<r,\qquad |\arg a|<\pi/2+\eta
\]
for some \(\eta>0\), the remainders after \(j\) powers, starting at degree zero, are bounded by \(C B^j j! |a|^j\) for all \(j\ge1\). We allow shrinking the sector while retaining opening greater than \(\pi\). All statements are uniform for \(k\) in a small complex disk about \(k_*\).

\paragraph{Uniform control of the direct solution.}
\(D+\kappa\) has factorial remainders uniformly in \(n\). Choose, for example, \(\eta<\pi/12\) and use rays \(H+u e^{i\phi}\), with \(\phi=0,\pm\pi/4\) chosen so that \(|\arg(a e^{i\phi})|\le\pi/2-\pi/12\). Along these rays \(|V_a|\le C/(H+u)^2\). For \(|a|(H+u)\) small this is the Taylor bound, and otherwise the real part of \(a(H+ue^{i\phi})\) grows at least as \(c|a|u-|a|H\), taking \(rH\) small. For \(h=f'/f+\kappa\) solve
\[
       h(y)=\int_y^\infty e^{-2\kappa(z-y)}
                              (\lambda V_a(z)+h(z)^2)\,dz .
\]
On each ray this is a contraction in the ball of radius \(C_0/(\kappa H^2)\) in sup norm, first fixing \(C_0\), then \(H\). The same estimate with \(H+u\) in place of \(H\) follows on subrays. The constructions agree on overlaps. Indeed iterate from zero, deforming the path for each integral in the intervening wedge by Cauchy's theorem. Throughout the wedge the same decay bounds hold on outward parallel rays (the angles between the rays are at most \(\pi/2\), and their real projections are positive). This also proves holomorphy there. Integrating \(h\) gives a solution asymptotic to a nonzero constant times \(e^{-\kappa y}\).

More explicitly, for two admissible directions all intermediate directions have the same angular margin. On their translated wedge every outward increment \(w\) has \(\Re w\ge |w|/\sqrt2\) and \(\Re(aw)\ge |aw|\sin(\pi/12)\). Thus there are no poles there once \(rH\) is small. For a bounded holomorphic iterate, the arcs closing the next integral at infinity cost \(O(R e^{-\sqrt2\kappa R})\) at distance \(R\) from its initial point. Induction gives the same iterate in the overlap, and the contractions converge locally uniformly.

Truncate the integral at ray length \(m\), a nonnegative integer. Successive differences at \(H\) are \(O(e^{-c\kappa m})\), as follows. The extra interval \([m,m+1]\) contributes at most \(C e^{-\sqrt2\kappa(m-u)}\) at \(u\le m\). With weight \(e^{c\kappa(m-u)}\), \(0<c<1\), the difference on the common interval has integral operator norm at most \(2C_0/((\sqrt2-c)\kappa^2 H^2)<1/2\) by factoring the difference of the squares. These differences are analytic with the same bound also on the whole disk \(|a|<c_0/(H+m+1)\), by the Taylor bound for the potential. Taylor remainders of degree \(j-1\) for a difference are bounded by \(C e^{-c\kappa m}(C_1(H+m+1)|a|)^j\), by Cauchy's estimate inside half the disk and by summing the polynomial and bounding the function outside. Summing in \(m\) gives the factorial estimate by comparison with the exponential integral of a power. Coefficients agree between sectors by uniqueness on overlaps.
\paragraph{Translation across the neck.}
For \eqref{eq:25} use the upward sloping ray at \(a=-i\ell\). In the upper half-plane the potential is \(T\)-periodic. Sufficiently high there the recessive solution is \(e^{-\kappa y}\) times a periodic factor tending to 1 up to constant normalization. Indeed substitute a series in \(e^{2i\ell y}\) with constant coefficient 1. The divisors are \(2ij\ell(2ij\ell-2\kappa)\) for \(j\ge1\), giving convergence near zero of the series variable by the same majorization. It is proportional to the ray solution by the zero Wronskian at infinity along that ray, and continuation in the pole-free upper half-plane gives \(f(z+T)=e^{-\kappa T}f(z)\). Take the boundary value at \(z=-y\) to get \eqref{eq:25} for \(0<y<T\). In particular \(g'(H)=-f'(-H)\) on this continuation. The endpoint on the negative real axis is reached from above.
\paragraph{Bounds after rotation.}
Both \(g(H)\) and \(g'(H)\), multiplied by \(e^{-C_2\kappa}\) for sufficiently large fixed \(C_2\), have uniform factorial remainders. Propagate the vector \((f,f'/\kappa)\) around the fixed semicircle of radius \(H\). Its transfer matrix is analytic on a full small parameter disk with bound \(\exp(C_H\kappa)\) by iteration. Combine this with the preceding estimate. Products of families with factorial remainders have such remainders by expanding the second factor through the remaining degree in each term from the first, using \(i!(j-i)!\le j!\). Bounded inverses with invertible limiting term also have them. Recursively solve for the formal inverse coefficients, bounded by \(C B_1^j j!\) by induction choosing \(B_1\) large enough to sum the geometric series of coefficient bounds. Multiply the truncated inverse by the actual family, estimate the remainders as for products and use bounded invertibility. Integrals on fixed contours and fixed derivatives in auxiliary holomorphic variables on smaller disks preserve these estimates.

There is uniqueness in this class. With all coefficients zero choose \(j=\lfloor(2B|a|)^{-1}\rfloor\) to get \(O(e^{-c/|a|})\). For any scalar evaluation set \(G(z)=F(1/z)\). On the vertical line \(\Re z=x\) sufficiently large, \(\int G(z)e^{wz}\,dz\) is holomorphic for \(|\Im w|<c/2\). Moving the line to the right shows it is zero for small real \(w\), hence for all real \(w\). Fourier uniqueness on that line gives \(G=0\) (equivalently convolve with Gaussian approximate identities). This proves uniqueness. An expansion solely on the real pinching ray without the wider sector would not justify this inference.

In port coordinates expand in \(e^{2\pi i n x}\). For the coefficient of mode \(-n\) on one side the opposite direct amplitude of mode \(n\) enters, with factor \(e^{2\pi i n\theta}\) in our convention \(x_{\rm other}=\theta-x\). Fix \(C_3>C_2+1\) sufficiently large, and use two independent variables
\[
       q_\pm=e^{-2\pi(T-C_3)}e^{\pm2\pi i\theta}.
\]
For output \(-n\) the trace and inward-to-port derivative are respectively the direct amplitude and \(D\) times it, plus the opposite amplitude times
\[
        e^{-C_3\kappa}q_{\operatorname{sgn}n}^{|n|}
                              (g(H),g'(H)).                \tag{26}\label{eq:26}
\]
These equations are exact for real sewing. Eliminate the direct amplitudes by the inverse of identity plus the small trace term. This gives a symmetric boundary form for the \emph{bilinear} integral (no conjugation), also for independent \(q_\pm\), as the following block calculation shows. Pair the input \(n\) at one port with \(-n\) at the other, \(n>0\), and put \(P=e^{-C_3\kappa}\left(\begin{smallmatrix}0&q_-^n\\q_+^n&0\end{smallmatrix}\right)\). The block is \((DI+g'(H)P)(I+g(H)P)^{-1}\). The bilinear Fourier pairing pairs this block with the block obtained by interchanging the ports, using the exchange matrix \(J_2\). Since \(P^tJ_2=J_2P\), the asserted symmetry follows. For \(q_-=0\) the off-diagonal trace update squares to zero. The derivative map is then the direct diagonal \(D\) plus just the opposite terms with \(n>0\) and \(W_n\) in place of \(g'(H)\). In particular a single orientation is retained, and it does not cancel against its reflection. All boundary forms are holomorphic in a fixed bidisk and have factorial remainders in \(a\). For the main diagonal use the trace bound \(\sum(1+|n|)|u_n(H)|^2\le C\|u\|_{H^1}^2\), obtained by averaging the elementary strip trace estimate on widths proportional to \(1/(1+|n|)\). The remainder terms after the principal diagonal \(-\kappa\) are compact form maps by the ordinary compact trace estimate.

\subsection{Mean phase and the passage to independent variables}\label{sec:12.2}

Use the coordinates \(A,B\) for the port mean in the two local solutions at zero with powers \(y^{1/2-ik},y^{1/2+ik}\), respectively. Their values and derivatives at \(H\) are analytic for small \(a\) by the recurrence just used. The real collar gives
\[
                B=\ell^{2ik} S(k) A .                     \tag{27}\label{eq:27}
\]
Indeed in the variable \(\ell y\) the equation is the fixed equation on \((0,\pi)\) with potential \(\csc^2\). Changing the normalization of each power gives \eqref{eq:27}. The two-end scattering matrix is symmetric, unitary for real \(k>0\), with equal diagonal entries and nonzero off-diagonal entries. Flux conservation gives the norm equality, hence bijectivity of the incoming coordinates by dimension. End interchange gives symmetry and zero transmission would force both Cauchy data at the opposite end to vanish. It is analytic locally by solving the two-dimensional system. In the two-copy case take its scalar restriction to sign \(\epsilon\) if \(\delta=+1\), and omit the mean if \(\delta=-1\).

The common diagonal of \(S(k)\) is not identically zero. In fact the even and odd solutions in \eqref{eq:15} have nonzero limiting linear slopes at \(k=0\), as shown in Section~\ref{sec:6}. Their incoming and outgoing coefficients at infinity have opposite simple-pole parts by the integral proof of \eqref{eq:16}, so both eigenphase ratios tend to \(-1\). The move from distance to the scaled conformal coordinate near an end uses \(r=\log(2/(\ell y))+O((\ell y)^2)\) and the common square-root normalization, which does not change that limit.

\begin{prop}[Independent phase and one transmission direction]
Assume neighborhood persistence along the sewing path. For \emph{every} sufficiently small \(a>0\), every small complex \(q=q_+\) with \(q_-=0\), and every \(z\) in some open disk about a suitable unit phase, there is a nonzero solution near \(\Lambda\) on the truncated cores with \eqref{eq:26}, \emph{zero old means and fluxes}, and
\[
                        B=z S(k) A .                      \tag{28}\label{eq:28}
\]
All values here lie in a fixed small complex energy disk, and tend uniformly to \(\Lambda\) as \((a,q)\to(0,0)\) after shrinking the phase disk. For the case without means the phase parameter is redundant.
\end{prop}

To prove the proposition, first replace \(z\) in \eqref{eq:28} by \(z\exp(2i(k-k_*)\xi)\), where \(\xi\) is an independent logarithmic parameter. For real sewing take \(\xi=\log\ell,\ z=e^{2ik_*\xi}\). For old cusps use the outgoing boundary equation of Section~\ref{sec:3} with zero prescribed input and record the old mean traces as additional rows. We use \(\lambda\) as local complex coordinate. For the finite port mean coordinates one may leave \(A,B\) as unknowns, imposing the trace equations as extra rows and inserting the corresponding normal derivatives into the form. Equivalently one may solve for the derivative from the trace when the trace map is nonsingular. Choose a unit \(z_0\) avoiding the finite list where this trace map at \(a=0,\lambda=\Lambda\) is singular, and avoiding the list \eqref{eq:19} in the coordinates of \eqref{eq:27}. The latter list is finite by the identical isometry argument with the two power coefficients. Indeed the flux form for the port data is \(k(\|B\|^2-\|A\|^2)\) by the Wronskian at \(y=0\). On the old-zero solution space this gives \(B=U A\) for a partial isometry extended to a unitary. The two excluded lists are the zeros of the trace determinant (nonzero at \(z=0\)) and of \(\det(U-zS)\), respectively. At the center, with \(q_\pm=0\), imaginary parts first force the old means to be zero. Then all port mean data vanish, so the kernel is exactly the limiting cusp space \(K\). The adjoint has the same kernel. This works for \(z\) near \(z_0\) by invertibility on a fixed complement, since the cusp vectors have identically zero mean data.

For detail, the core form includes the retained nonconstant old tails as in Section~\ref{sec:3}, and the negative of the port derivative map as boundary term (conformal energy). It is a coercive form after retaining the positive principal trace diagonal and adding mass, plus a compact map, by the trace bounds, compact mass embedding and Section~\ref{sec:3}. Eliminate the complement of \(K\) using the inverse at the center and the inverse series. This leaves a square matrix \(M\) of size \(m=\dim K>0\) and additional old rows \(C\). At \(a=q_\pm=0\) the first energy derivative of \(M\) at \(\Lambda\) is negative definite in a real orthonormal basis, independently of \(z,\xi\). It is minus the full cusp mass. Indeed for a real recessive mode \(f(H)=1\), put \(\dot f=\partial_\lambda f\). Then \((f\dot f'-f'\dot f)'=-V_a f^2\), \(\dot f(H)=0\), and the Wronskian vanishes at infinity. Thus \(\partial_\lambda D=\int_H^\infty V_a f^2\,dy\) and the negative derivative map contributes minus the tail mass, while all mean terms have zero arguments. Derivatives of the eliminated vectors drop out against the adjoint kernel. We may thus normalize this derivative to \(-I\). At the center the exponential in the phase equals one for every \(\xi\), and its derivative multiplies zero port means. On \(|\lambda-\Lambda|\le c_0/(1+|\xi|)\) the change in its exponent is \(O(c_0)\), so the complement inverse remains uniformly bounded for small \(c_0\). The construction is bounded holomorphic for \(|\lambda-\Lambda|(1+|\xi|)\) small and \(z\) near \(z_0\), with factorial remainders in \(a\). In particular it uses no inverse at a cusp pole on the full space.

\begin{lemma}[Common root on a shrinking contour]
Let \(M,C\) be the reduced matrices above and put \(r_\xi=c(1+|\xi|)^{-2}\).
For \(|a|+|q_+|+|q_-|\le c' r_\xi\), existence of a joint kernel at some energy within \(r_\xi\) of \(\Lambda\) is equivalent to the simultaneous vanishing of finitely many scalar tests. Their transmission coefficients admit expansions in \(a\) with coefficients polynomial in \(\xi\) and holomorphic in \(z\). At every fixed order the remainder constants grow at most polynomially in \(1+|\xi|\). For bounded \(\xi\) the remainders satisfy the factorial estimates of Section~12.1.
\end{lemma}
\begin{proof}
On a circle of radius \(r_{\xi}=c(1+|\xi|)^{-2}\) around \(\Lambda\), \(M\) at zero opening and zero transmission is \(-(\lambda-\Lambda)I+O((1+|\xi|)^2|\lambda-\Lambda|^2)\) by Cauchy estimates. Choose \(c\) small. The first remainder estimate in \(a\) and Cauchy estimates on a fixed transmission bidisk bound the perturbation there by \(O(|a|+|q_+|+|q_-|)\), uniformly in \(\xi\). For \(|a|+|q_+|+|q_-|\le c' r_{\xi}\) the determinant then has exactly \(m\) zeros inside, by homotopy on that circle, with inverse matrix norm there \(O(1/r_{\xi})\). Form their monic polynomial \(p\) in \(X=\lambda-\Lambda\) by power sums from contour integrals of the logarithmic derivative and the elementary symmetric recursions. Reduce each maximal minor \(h\) of the augmented matrix modulo \(p\), by the polynomial in \(X\)
\[
        \frac1{2\pi i}\int_{|v|=r_{\xi}}
             \frac{h(v)}{p(v)}\,\frac{p(v)-p(X)}{v-X}\,dv .
\]
Here functions are written in the shifted variable. The coefficient of each monomial is a contour integral of products and inverses on that circle, with no need to enumerate the moving roots. The formula differs from \(h(X)\) by a holomorphic multiple of \(p(X)\) inside. In \(\mathbb C[X]/(p)\) take all these remainders times \(1,X,\ldots,X^{m-1}\) as columns, reducing again modulo \(p\). All \(m\)-rowed minors of this column matrix vanish exactly when there is a common root, by the Euclidean algorithm. Call the resulting scalar tests \(F\). This includes multiple roots.

Each Taylor coefficient in \(q_\pm\) of \(F\) has an asymptotic expansion in \(a\) whose coefficients are polynomials in \(\xi\), holomorphic in \(z\). For fixed orders the remainder after degree \(j-1\) is \(O_j((1+|\xi|)^{N_j}|a|^j)\) for some finite exponent (also depending on the transmission orders). To verify the bound, use the preceding circle, on which \(1/p\) is polynomially bounded in \(1+|\xi|\) by locating the roots within half the radius with smaller \(c,c'\), so that \(|p|\ge(r_\xi/2)^m\). For example on the contour, to expand any inverse through a fixed degree, multiply the finite formal inverse by the actual operator as in Section~\ref{sec:12.1} and then use the actual inverse bound on the residual. This only uses finitely many copies of the inverse bounds for that order. For energy derivatives one can use adjacent circles inside and outside the given circle at fixed fractional distances. All fixed-order product, inverse and Cauchy estimates then cost only powers of \(1+|\xi|\), also on transmission circles of radius a small multiple of \(r_{\xi}\). To see polynomial dependence of the coefficients themselves, at zero parameters \(p=X^m\). Expand the contour formulas to the specified finite order. Inverses of the unperturbed \(M\) have a simple pole with constant leading matrix, and the residues use only finitely many Taylor coefficients in \(X\). Those coefficients are polynomial in \(\xi\) by the exponential introduced in \eqref{eq:28} and the \(\xi\)-independent inverses at \(X=0\). For bounded \(\xi\), on a fixed contour the remainders have the factorial bounds of Section~\ref{sec:12.1}.

In particular the same tests can be used for all real twists at fixed physical length. Their definition only involves inverses on the contour and on the fixed complementary space. The factor \(\exp(2i(k-k_*)\xi)\) need not be bounded on a fixed energy disk as \(\xi\to-\infty\). It is bounded on the shrinking disk, and at each order in \(X\) its Taylor coefficient is a polynomial of degree at most that order in \(\xi\).
\end{proof}

\paragraph{Extraction of a single orientation.}

For the real sewing with \(e^{2ik_*\xi}\) in the chosen arc, the persistent value lies inside the circle by \eqref{eq:18}, since \(L=|\log\ell|+O(1)\). The central space is nonempty by the good-phase limit (or else the complement inverse directly rules out these values). The port representation does not lose a solution supported on the removed collar, by uniqueness for zero Cauchy data and the trace inverses in \eqref{eq:26}--\eqref{eq:27}. Neighborhood persistence implies the tests vanish for a real interval of twists at that length, then for every real twist by analyticity of these same tests on the circle of transmission parameters. Write \(F_{uv}\) for their two-variable Taylor coefficients. Taking the \(j\)-th angular harmonic for \(j\ge0\) and dividing by \(e^{-2\pi j(T-C_3)}\) gives
\[
      F_{j0}(-i\ell,z,\xi)
        =O_j\big((1+|\xi|)^{N}e^{-4\pi(T-C_3)}\big),
           \quad \xi=\log\ell,\quad z=e^{2ik_* \xi}.
\]
Indeed, with \(u=e^{-2\pi(T-C_3)}\) the divided coefficient is \(\sum_{v\ge0}F_{j+v,v}u^{2v}=0\). On a transmission bidisk of radius \(R=c''r_\xi\) the tests are bounded by \(C(1+|\xi|)^M\). Thus the tail from \(v=1\) is bounded by \(C(1+|\xi|)^M R^{-j}(u/R)^2/(1-(u/R)^2)\). With no mean use any fixed \(z\). Otherwise fix each unit \(z\) on a small arc and take the sequence of \(\xi\to-\infty\) giving that \(z\). Successive division by powers of \(-i\ell\) shows inductively that each coefficient polynomial in \(\xi\) tends to zero on that sequence and hence is identically zero. Continue the polynomial coefficients in \(z\) by the identity theorem. Only now set \(\xi=0\). Factorial uniqueness on the wider sector implies \(F_{j0}=0\) identically there for each \(j\). The common fixed contours at \(\xi=0\) give a common domain by holomorphy, proving \eqref{eq:28}. This argument extracts a transmission harmonic \emph{before} dropping exponentially small terms.

\section{The cone triangle test}\label{sec:13}

Let \(P_a\) be the doubled triangle of angles \(0,0,a/2\), \(0<a<2\pi\). Let \(J\) interchange the halves, \(B_1\) reflect each triangle in the bisector exchanging its ideal vertices, and \(H_1=JB_1\) be the half-turn. The harmonic index at the cone is measured in the full period-one coordinate and has sign \((-1)^n\) under \(H_1\). Write \(D\) for odd and \(N\) for even under \(J\) in this section. On the half triangle these give Dirichlet and Neumann conditions on the original sides. In a half-turn sector \(\delta\), the bisector sign is \(-\delta\) for \(D\) and \(\delta\) for \(N\).

The two relevant indices play different roles. The limiting strip energy will choose a transverse frequency \(n\pi\), whereas a reflection sign determines the first transmitted index \(d\).
\[
\begin{array}{c|ccc}
 \delta & D\text{ bottom} & N\text{ bottom} & d\\ \hline
 -1 & \text{Neumann} & \text{Dirichlet} &1\\
 +1 & \text{Dirichlet}& \text{Neumann} &2
\end{array}
\]

We will need the following facts about a value persisting as a \emph{regular cone} cusp eigenvalue as \(a\) varies.

\begin{enumerate}
\item There is no such arc in \(N\). Any \(D\) eigenvalue germ continues on \(0<a<2\pi\), is nonconstant, and is simple in the full cusp space except at isolated parameters locally along the germ.
\item Put \(d=1\) for \(\delta=-1\), \(d=2\) for \(\delta=+1\). Outside a countable set along each \(D\) germ, every positive index \(j\) of parity \((-1)^j=\delta\) has nonzero cone coefficient, both for the eigenline and for the regular \(N\) channel of the same half-turn sign at that energy. In particular this holds at the first allowed index \(d\). If \(\delta=+1\), the regular \(N\) channel also has nonzero value at the cone point. The \(D\) eigenfunction itself vanishes there. Statements involving oscillatory channels refer to energies above \(1/4\).
\end{enumerate}

For the last assertion about channels we will use analytic continuation of the one-dimensional outer mean boundary problem, including at energies below \(1/4\), as detailed below. No assertion of absence at every cone angle is needed.

\subsection{A half strip and its transverse modes}\label{sec:13.1}

Put the two ideal vertices at 0 and infinity, the vertical sides at \(x=0,1\), and the third side on the circle through 0 and the finite vertex, with real center. The bisector circle centered at 0 through that vertex has radius \(R\), and \(t=R^{-1}=\cos(a/4)\). This follows by measuring the angle from the vertical at the vertex. The part at infinity, in \(u=y-R\), is
\[
  0<x<1,\qquad u>h_t(x)=-\frac{t x^2}{1+\sqrt{1-t^2x^2}} .
\]
Thus with \(E=t^2\lambda\) the energy equation has ordinary Euclidean gradient and mass density \(w_t=(1+tu)^{-2}\), with bottom sign as above. Use the fixed strip \(v>0\) by \(u=v+\chi(v)h_t(x)\), with \(\chi=1\) near zero, zero for \(v\ge3/4\), smooth nonincreasing. This is a diffeomorphism. On \(v\le1\) the energy and mass coefficients differ from the flat strip with weight \(w_t(v)\) by \(O(t)\) with bounded \(t\)-derivatives near zero. All transformations are analytic locally for \(0<t<1\).

The form compactness and analytic continuation used in Section~\ref{sec:2} apply here. At finite corners use the strip charts and reflection for Sobolev compactness. On the infinite tail use sine modes \(j\ge1\) for \(D\), cosine modes \(j\ge0\) for \(N\), normalized in \(L^2(0,1)\). For \(N\) remove the mean above \(v=1\) in the truncated problem and require also its missing flux. The fixed-space forms are locally equivalent, including mass and its derivatives at infinity since \(t\) is locally bounded away from zero. In \(D\) there is no mean. The regularity convention at the cone agrees with these form spaces. In a wedge about the vertex use hyperbolic polar coordinates and expand in angular sines or cosines with the corresponding end conditions. Each radial equation in conformal disk radius \(r\) has the form of Section~\ref{sec:4} with exponent \(\nu\ge0\) the angular frequency, possibly nonintegral. The same twice-integrated equation gives a solution \(r^\nu(1+O(r^2/(1+\nu)))\), and the second solution has infinite energy (logarithmic at zero frequency). This justifies finite-energy reflection and extraction of individual coefficients. The point imposes no further weak condition, by logarithmic cutoffs or by the radial equations. Along a compact arc the derivative bound \eqref{eq:4} gives continuation of values and the analytic kernel rule of Section~\ref{sec:2} applies.

Consider any such continued cusp branch, normalized in the weighted mass. There are constants independent of small \(t\) with
\[
       E\ge c>0,\qquad
       \frac{t E'}E= 2\int_{v\ge1}\frac{tv}{1+tv} w_t |U|^2\,dx\,dv+O(t).
       \tag{29}\label{eq:29}
\]
Here \(U\) is the flattened eigenfunction. The lower bound follows from transverse Poincaré on the tail and the strip estimate on the cap using a strip above it. The derivative follows from \eqref{eq:4}, bounding the cap terms by mass and energy. In particular \(E\) is bounded above, has a positive limit \(E_*\), and the integral on the right is integrable in \(|d\log t|\). This follows by adding \(Ct\) to \(\log E\) to get a nondecreasing bounded-below function of \(t\). The estimate holds for any local normalized analytic choice in a persistent eigenspace, with one uniform error bound. It already excludes a constant \(\lambda\).

Use a sequence \(t\downarrow0\) with \(t E'\to0\), to be refined below. The mass at \(tv>\eta\) is \(o(1)\) for each fixed \(\eta>0\). On the tail a coefficient \(f_j\), \(j\ge1\), satisfies
\[
 -f_j''+(j\pi)^2f_j=E w_t f_j,\qquad
 |f_j'(1)|^2+(E w_t(1)-(j\pi)^2)|f_j(1)|^2
      =2t E\int_1^\infty(1+tv)^{-3}|f_j|^2\,dv .          \tag{30}\label{eq:30}
\]
Differentiate the left expression at variable \(v\) and integrate to get the identity. The decaying line is unique by the Wronskian, exists by the Volterra construction in the cusp, and varies analytically locally, using fixed positive \(t\). For any fixed \(j\) with \((j\pi)^2<E_*\), the Cauchy vector at 1 has norm \(O(\sqrt t)\). Its tail mass is actually \(o(1)\). On \(1\le v\le\eta/t\) for small fixed \(\eta\) the expression on the left is positive definite and nonincreasing, bounding that mass by \(C\eta\). The remaining mass tends to zero, then let \(\eta\downarrow0\). Hence these Cauchy vectors are \(o(\sqrt t)\).

\begin{lemma}[Uniform strip estimates]
Call a transverse mode low if \((j\pi)^2\le E_*\), and high otherwise. Let \(R_0\) be the sum of the norms of the low Cauchy vectors at \(v=1\). For \(E\to E_*\) and \(t\) sufficiently small, solutions with decaying positive modes satisfy
\[
 \|U\|_{H^1(\mathrm{cap})}\le C R_0,\qquad
 \|U_{\mathrm{high}}\|_{H^1(\mathrm{strip})}\le Ct R_0 .
\]
On the cap, each low mode differs in \(H^1(0,1)\) by at most \(CtR_0\) from the flat solution with the same data at \(1\). The mean need not decay.
\end{lemma}
\begin{proof}
The low modes include zero in \(N\). The high projection of \(U\) in full unweighted \(H^1\) is bounded by \(Ct\) times the cap \(H^1\) norm of \(U\). Indeed test the equation with the flat strip form on the left and the cap perturbation on the right, using the high projection. Its flat form is uniformly coercive on these modes and the changed coefficients are supported on the cap. This works also for a solution with a nondecaying \emph{mean only}, since the test has no mean and one can exhaust the tail. Each low mode on the cap is within \(Ct\|U\|_{H^1(\mathrm{cap})}\) in \(H^1(0,1)\) of the flat ODE solution with its Cauchy data at 1. For a direct verification the projected weak equation has error \(\int (b_0\bar v+b_1\bar v')\) with the two \(L^2\) norms bounded by that quantity and coefficients vanishing near 1. Here the reference equation retains the exact weight \(w_t(v)\), including on the cap. Use \(f'-b_1\) as the derivative variable, so the first order system has \(L^2\) forcing of that size. Its Neumann datum at zero is the corrected derivative, zero when the bottom is Neumann. The Dirichlet condition is unchanged. Consequently the cap norm is at most a constant times the sum of the low Cauchy norms, by absorption. The low Cauchy vectors must satisfy their flat bottom conditions transported to 1 up to \(O(t)\) times that sum. These arguments include the mean with zero data at 1 for a cusp branch.
\end{proof}

If there is no threshold \(E_*=(n\pi)^2,\ n\ge1\), the preceding estimates contradict normalization. Thus there is such an \(n\). The threshold Cauchy vector tends to zero. Otherwise a subsequential nonzero flat limiting affine solution on the tail would have finite unweighted mass by exhaustion, impossible. Boundedness of its Cauchy data follows from mass and energy on a fixed strip and the ODE. Hence the cap mass tends to zero and the \(n\)-th tail mass tends to 1. By the concentration just proved, the integral on the right side of \eqref{eq:30} without \(2tE\) also tends to 1 in this mode. Its Cauchy norm \(r_n\) is therefore at least \(c\sqrt t\). After division by \(r_n\) and a subsequence the solutions converge in local strip \(H^1\) to a nonzero multiple of
\[
    \psi_n(x)\quad\text{or}\quad v\psi_n(x)                 \tag{31}\label{eq:31}
\]
for a Neumann or Dirichlet bottom, respectively, where \(\psi_n\) is the transverse mode. Indeed all lower Cauchy data divided by \(r_n\) tend to zero, and the high estimate and continuous dependence give this convergence. All assertions so far work for any sequence with \(tE'\to0\), and for all vectors in a block of equal persistent germs.

\subsection{Mean obstruction and lower resonances}\label{sec:13.2}

For an \(N\) cusp branch take a solution \(\phi(u)\) of \(-\phi''=E w_t\phi\) with data \((1,0)\) at 0 for a Neumann bottom and \((0,1)\) for a Dirichlet bottom. Use Green's identity with the actual unflattened solution between the bottom and \(u=1\). The top contributes zero by cuspidality, and the vertical sides contribute zero. For a Neumann bottom the remaining identity is \(\int U(x,0)\phi'(h_t(x))\,dx=0\) in flattened coordinates. Divide by \(tr_n\). Since \(\phi'(h_t)/t\to E_*x^2/2\), this contradicts
\[
                 \int_0^1 x^2\cos(n\pi x)\,dx
                       =2(-1)^n/(n\pi)^2\ne0 .             \tag{32}\label{eq:32}
\]
For a Dirichlet bottom pair the conormal derivative with \(\phi(h_t)/t\to-x^2/2\) instead. Convergence in this pairing follows by lifting the smooth data with a fixed cutoff vanishing near the top and using the weak flux formula, the convergent coefficients and \eqref{eq:31}. The vertical sides are Neumann. The same contradiction results. Thus no \(N\) cusp germ persists. In particular at a given continued analytic energy the \(N\) cusp coincidences are locally isolated by Section~\ref{sec:2}.

For \(D\) we refine the sequence to ensure no lower channel is resonant with either bottom condition. The argument is included since an uncontrolled lower resonance could change the coefficient in \eqref{eq:31} for a scattering solution. For \(1\le j<n\) take the real decaying line of \eqref{eq:30}, normalized to unit Cauchy norm at 1. Write its projective angle \(\theta_j\) at 1 using a continuous lift on \(s=\log t\) intervals of length one. Up to an overall sign its derivative is
\[
    \int_1^\infty
      \left(tE'-2E\,\frac{tv}{1+tv}\right)w_t |f_j|^2\,dv .
      \tag{33}\label{eq:33}
\]
This follows by differentiating the ODE and integrating the Wronskian, with zero endpoint contribution at infinity. For fixed \(t>0\) differentiated decaying tails have that decay by the Volterra equation. Here \(\int w_t |f_j|^2\le C/t\). Indeed \eqref{eq:30} bounds the mass with weight \((1+tv)^{-3}\) by \(C/t\). Up to \(v=C_0/t\) this suffices, and beyond it choose \(C_0\) large so the potential gap is positive. Multiplying by a cutoff squared times \(f_j\) with transition of unit width just before that point controls the remaining mass by the preceding unit strip. Moreover \(\int (tv/(1+tv))w_t|f_j|^2\ge c/t\). On \([\eta/(2t),\eta/t]\) the oscillator energy is bounded above and below by positive constants by its differential equation and uniform positivity of the coefficient on the entire preceding interval. The mass on each unit subinterval is bounded below by compactness of the initial unit directions and convergence of translated coefficients along subsequences to constants. This proves the lower bound.

On \([\log T_0,\log T_0+1]\) as \(T_0\downarrow0\), \(\int|t E'|\,ds=o(1)\) by \eqref{eq:29}. Thus the angles in \eqref{eq:33}, up to sign, have derivatives between \(c/T_0\) and \(C/T_0\) apart from additive errors of total variation \(o(1/T_0)\) in the angles. For each fixed bad arc of radius \(\eta_1\) modulo \(\pi\) the time spent in it is \(O(\eta_1)+o(1)\). Indeed integrate the signed angular derivative times the arc indicator by a primitive on the line, whose change is bounded by \(2\eta_1(1+|\Delta\theta|/\pi)\), and subtract the integrated error. The two transported bottom lines at 1 converge to fixed lines for each lower \(j\). Exclude small fixed arcs about both limiting lines for all lower \(j\), then also the set where \(|tE'|\) exceeds the square root of its interval integral (if zero, omit this step). Positive time remains. This proves the asserted refinement.

For a continued \(D\) value the threshold decaying line at 1 now converges to the transported line of its bottom condition by \eqref{eq:31}. The other bottom line stays separated by the nonsingular fundamental matrix. In the same bottom type the map from a cusp eigenspace to the single threshold decay amplitude is injective on this sequence. If it is zero, the separated lower lines and the cap estimates bound all low data by \(Ct\) times their sum, so the solution vanishes. For the opposite bottom condition the threshold line too is separated, giving no \(D\) eigenvector. This excludes any persistent multiplicity, also across signs. By the analytic arguments of Section~\ref{sec:2}, coincidences along a chosen germ are locally isolated. One may choose the refined sequence avoiding all such isolated points.

For the \(N\) channel with the same \(\delta\) as this \(D\) branch the bottom condition is the opposite one. Its decaying positive transverse lines are identical to those of the sine problem since the radial equation for index \(j\) is identical. Therefore all the low positive lines are separated from the required bottom lines. At these high energies use Section~\ref{sec:3} to obtain a channel with nonzero mean. Normalize its mean Cauchy norm at 1 to 1. The cap estimates give total positive low Cauchy norm \(O(t)\), and high norm \(O(t)\) by absorption. Thus, up to a nonzero constant after a subsequence, the local limit is \(\cos(n\pi v)\) for Neumann bottom and \(\sin(n\pi v)\) for Dirichlet bottom. This argument uses the full solution and allows scattering phase changes.

\subsection{Reading the corner and continuing a nonvanishing test}\label{sec:13.3}

The vertex is the bottom right corner. In the metric rescaled by \(R^2\) the cap converges smoothly before flattening to a Euclidean region and its wedge angle tends to \(\pi/2\). On any small fixed annular sector about that vertex use distance in the rescaled metric and angular variable divided by the wedge angle. These coordinates converge smoothly to Euclidean polar ones there, by the explicit hyperbolic metric or the geodesic ODE. The rays are geodesics. The separated radial factors normalized by the first power at the vertex converge for each fixed harmonic, by the twice-integrated equation in Section~\ref{sec:13.1} applied in the rescaled conformal chart (the spectral parameter is \(E\)). In particular nonzero projection on a limiting harmonic in an annular sector implies a nonzero corresponding coefficient for all sufficiently late terms. For the limit in \eqref{eq:31} in \(D\) the first homogeneous term at the corner is a nonzero multiple of \(1-x\) or \((1-x)v\). These are exactly the degree 1 and 2 wedge harmonics, respectively. For the opposite-bottom \(N\) channel the first case has a nonzero degree 1 term \(v\). In the second case the constant is nonzero and the quadratic term proportional to \(v^2\) has nonzero degree 2 angular projection. The wedge frequencies in the unscaled metric are \(2\pi d/a\), identifying precisely the full-cone indices \(d\) asserted above. For positive \(a\) the corresponding nonzero trace coefficient can also be read on any sufficiently deep port section where the decaying radial factor has no zero.

In fact fix any \(j>0\) of the required parity. Put \(1-x=r\sin\theta,\ v=r\cos\theta\) in the limiting quadrant. Up to nonzero constants the two \(D\) limits are \(\sin(n\pi r\sin\theta)\) and \(r\cos\theta\sin(n\pi r\sin\theta)\). In the first case the degree \(j\) term for odd \(j\) contains \(\sin^j\theta\), and in the second for even \(j\) it contains \(\cos\theta\sin^{j-1}\theta=j^{-1}(\sin^j\theta)'\). Both have nonzero \(\sin(j\theta)\) component by expanding in exponentials. For \(N\) the degree \(j\) term of the corresponding sine or cosine of \(n\pi v\) is a nonzero multiple of \(r^j\cos^j\theta\), with a nonzero \(\cos(j\theta)\) component. Lower degrees are orthogonal to that harmonic by the wedge boundary conditions. Thus for each index separately an annulus detects the desired coefficient. The annulus and the point on the sequence may depend on the index.

For clarity, these nonvanishings propagate as generic tests along the entire real analytic energy germ. \(D\) eigenlines continue locally in analytic frames by Section~\ref{sec:2}, even at isolated collisions by removal of common zeros. For \(N\) on the half strip leave the upper mean trace free and impose an arbitrary fixed Robin parameter there, with a unit inhomogeneous term. Local analytic Fredholm elimination as in Section~\ref{sec:3} gives a meromorphic solution if the operator is invertible somewhere along the germ. To justify this globally, on each small interval approximate the compact part of the shifted form by finite rank as in Section~\ref{sec:3}, reducing invertibility to a finite analytic determinant. Invertibility at one point then propagates off isolated zeros along overlapping intervals. Choose a nonreal Robin parameter in real flux units, for example \(i\). On a real energy the homogeneous kernel then consists exactly of cusp vectors by imaginary parts. The refined sequence has no such kernel in this sector. The solution spans the same one-dimensional regular solution line as the Eisenstein channel wherever the latter is used. Two independent solutions would have proportional mean data by the Wronskian, giving a cusp vector. This Robin formulation crosses threshold without a choice of square root. Cone harmonic extraction is analytic locally, for example via integration against the regular angular and radial mode on a fixed small annulus in polar identifications. Such identifications can be used in the fixed form spaces by interpolating with the strip charts on a compact region as in Section~\ref{sec:1}, keeping the rays matched. Equivalently use the separated radial ODE on that annulus. Thus the nonzero tests just found cannot vanish identically on any open subarc. Taking the countable union of the isolated exceptional sets over the indices proves both facts at the beginning of Section~\ref{sec:13}.

\section{The four-punctured sphere}\label{sec:14}

We give the finite-dimensional details of selecting the eigenvalue at \(q=0\) in \eqref{eq:28}. On either component with the old cusp conditions, allow arbitrary port \emph{mean} Cauchy data, keeping the regular nonconstant port condition at \(q=0\). A solution with both port mean data zero is called a zero-mean solution here. It extends regularly across the cone. All statements are local near \(\Lambda\).

First, even without any equation on the port mean the permissible energies on each component are discrete in a sufficiently small disk for sufficiently small \(a>0\). Here are details of this occasionally useful overdetermined test. Use the old truncated Dirichlet problem with its missing flux rows, and one free inner port mean trace with its flux to be read off from the equation. At \(a=0\) and a regular energy of the all-Dirichlet problem the old flux for prescribed unit port mean is a meromorphic vector not identically zero, by the zero-energy flux argument of Section~\ref{sec:9} (one prescribed port, all other ends old). Thus one can choose a nearby regular energy at which there is no solution. In a small disk about \(\Lambda\) reduce the all-Dirichlet problem by eliminating the complement of its entire center kernel, retaining the free trace column and all missing old rows. This is an analytic rectangular matrix by the same lift and form argument as \eqref{eq:14}, with coefficients continuous down to \(a=0\) by \eqref{eq:24}. At the selected energy some full column minor is nonzero and remains so for small \(a\). Hence the permitted energies are discrete, finite in a smaller closed disk. If the port mean is forbidden by symmetry this follows already from the ordinary Dirichlet problem. For the four-ended component with no cusp forms at \(a=0\), the zero-mean kernel stays zero throughout a sufficiently small disk, by injectivity of the corresponding finite matrix at the center.

At a fixed allowed energy, modulo the zero-mean solutions, the image of the port pair \((A,B)\) has dimension at most one by the bilinear Green identity. For real energies here a nonzero line has both coordinates nonzero, of equal modulus by flux conservation. On \(Y\) this last nonvanishing holds even for complex energies sufficiently near \(\Lambda\) and small \(a\), whenever the line exists. Otherwise normalize its data to unit norm and pass to a limit. The solutions are bounded in the finite reduction and hence on the cores, since a normalized blowup would give a zero-mean kernel at the center on \(Y\). A limiting nonzero line must obey the real flux identity.

Consequently at \(q=0\) only finitely many \(z\) in \eqref{eq:28} can give solutions \emph{other than} sums of zero-mean solutions, after shrinking the energy disk as above and taking \(a\) sufficiently small. In the two-copy case this is the intersection of a fixed line with the scalar relation \eqref{eq:28}. In the other case, if both lines exist and are spanned by \((A_j,B_j)\), the equation for their two multipliers has determinant
\[
          \det\big(\operatorname{diag}(B_j)
                    -z S(k)\operatorname{diag}(A_j)\big).
\]
Its constant and quadratic coefficients cannot both be zero, by the two nonzero coordinates on \(Y\), invertibility of \(S\), and the nonzero pair on \(P\). With just one line the result is immediate. Here the finite exceptional set may depend on \(a\). We always work inside the root contour of Section~\ref{sec:12}, which can be made smaller at the outset. In particular the zero-mean values left for generic \(z\) are real.

Along \(P_a\) the possible zero-mean values for generic \(a\) in this disk are simple \(D\) germs. Indeed a regular \(N\) cusp value occurs for at most countably many \(a\) by Section~\ref{sec:13} and the local truncated spectral argument of Section~\ref{sec:2} in countably many windows. The \(D\) spectrum has only countably many germs to follow (continue the countable spectrum from a fixed interior point of the angle interval). We may delete all isolated coincidences and exceptional coefficient tests from Section~\ref{sec:13}. In using Section~\ref{sec:13} near \(a=0\), take \(H\) sufficiently large for the fixed energy disk. Here analytic simplicity concerns the actual cusp kernel, regardless of coincidences in an artificial truncated spectrum. A zero-mean solution regular across the tip is determined by its core restriction, since each decaying tail with fixed trace is unique. At a cone the regular harmonic with prescribed nonzero leading coefficient is nonzero at \(H\), since on \(y\ge H\) the coefficient in \eqref{eq:24} is strictly positive for real \(a\) and the decaying solution cannot have a zero by integration of the equation. Thus the tests on the sector coefficients apply at the section itself.

We spell out a local selection detail. For fixed such \(a,z\), \eqref{eq:28} gives solutions for all small \(q\). Some root at \(q=0\) is approached along nonzero \(q\to0\) by compactness of the contour reduction. It is one of the simple \(D\) values above, with eigenvector \(w\) on \(P\) (and its specified copy, or zero on \(Y\)). There is an analytic solution germ in \(q\) through that value. Indeed the augmented finite matrix has kernel dimension one there, with derivative in energy on this vector transverse to its range. Pair against \(w\) using the bilinear weak equation, taking \(w\) real. The mean terms vanish and the derivative is minus the full positive mass, including regular nonconstant tails as in Section~\ref{sec:12}. This test works on the augmented equations or before elimination, since \(w\) annihilates the range and the eliminated columns. Normalize by a fixed functional nonzero on \(w\), using the same functional and value for all phases, and choose a square nonsingular subsystem in the vector and energy variables. The implicit function theorem gives the germ and all remaining equations hold by the accumulating sequence. Thus for each generic \(z\) at least one of finitely many such \(D\) values gives a germ. In the absence of a phase use the same argument once.

Write \(d\) for the index of Section~\ref{sec:13} for \(w\). In \eqref{eq:26} with \(q_-=0\) all coefficients of positive order less than \(d\) kill \(w\). By the nonsingular normalized subsystem all solution and energy corrections of those orders vanish. At order \(d\) the flux forcing on the opposite component is a single harmonic \(-d\) of amplitude
\[
                       e^{-2\pi d C_3} W_d\, w_d(H)\ne 0 .       \tag{34}\label{eq:34}
\]
In the two-copy reduction include the nonzero sign \(\epsilon\). There is no other nonconstant forcing except the energy derivative, which can also be handled by extending the differentiated regular tails on the cone. The derivative at the cone has finite energy in the nonconstant modes. In the bilinear pairing with a regular even channel the energy variation against \(w\) vanishes by \(J\) parity, including the full tails.

In the two-copy case take the old \(N\) channel of sign \(\delta\) from Section~\ref{sec:13}. If \(\delta=-1\) there is no port mean and \eqref{eq:34} pairs nontrivially with this channel, contradicting the old cusp conditions by Green's identity. If \(\delta=+1\), for the same fixed \(a\) one \(D\) value must work for infinitely many \(z\). For these \(z\) the order-\(d\) forced mean pair on \(P\) must be the same. To check this, subtract two normalized derivative equations. Pairing with \(w\) first fixes the energy correction independently of \(z\). The difference is then a homogeneous old-cuspidal solution allowing a free mean at the cone. Such a solution has \emph{zero} mean pair. Indeed its possibly singular mean is \(c_1+c_2 y+o(1)\) with derivative \(c_2+o(1/y)\), by the integrable exponentially decaying potential in \eqref{eq:24} at index zero (integrate twice using a linear growth bound). The regular channel has nonzero constant limit by Section~\ref{sec:13}. Their bilinear Green identity forces \(c_2=0\). The remaining regular solution is a multiple of the simple \(D\) eigenvector, which has zero mean. The cutoff identities here use exponential decay of nonconstant modes at the cone and at old cusps. Now a fixed pair satisfying \eqref{eq:28} for infinitely many \(z\) must be zero. The forced equation paired with the same even channel again gives the contradiction \eqref{eq:34}, since the channel has nonzero \(d\)-th coefficient. This proves \(G(0,4)\).

\section{The five-punctured sphere}\label{sec:15}

We justify the receiving-channel test needed when the other component is \(Y\). Use a second separating cuff of length \(b>0\) and twist \(\tau\) in \(Y\), separating the port and one old cusp from the other two old cusps. Write \(Y_{a,b,\tau}\) for the conic component and \(Y_{0,b,\tau}\) for the complete four-ended component before the first opening. Use the connected range \(0<b<b_0,\ |\tau|<1\), with \(b_0\) sufficiently small for the disjoint geometric truncations of Section~\ref{sec:12}. Angle and length ranges may be shrunk below. The geometric family exists simultaneously for \(0<a<a_0,\ 0<b<b_0\), with fixed small \(a_0,b_0\) from the compact polygons, independently of the spectral value. Deeper port sections when needed are inside the conic end. Choose angular origins from the seams.

\paragraph{Receiving-channel assertion.} For generic fixed \((b,\tau)\), along each continued \(D\) germ \(\lambda(a)\) on \(P_a\) tending to a finite pant cusp energy \(\Lambda>1/4\) at zero, the following holds for generic sufficiently small \(a>0\). At \(\lambda(a)\), \(Y_{a,b,\tau}\) has no regular cusp vector and, for each positive index of the germ's parity, some regular old channel has a nonzero cone coefficient of that index. The channel may depend on the index. We shall use just \(+d\). Here and in the proof one may take generic to mean off a countable union of proper local real analytic zero sets. It suffices to consider bounded germs near zero. Any \(D\) germ approaching the disk of Section~\ref{sec:14} arbitrarily near zero in fact tends to a pant cusp energy. To see the latter assertion when needed, enclose the disk between two gaps of the limiting \(D\) spectrum. In \(D\) all means are absent, and the finite-energy core reduction \eqref{eq:24} converges in operator norm on bounded energy disks (use a sufficiently high \(H\)). At regular real endpoints it stays invertible, and the same holds on any compact interval disjoint from the limiting spectrum. Thus a continuous germ visiting the disk arbitrarily near zero is trapped between those endpoints, and shrinking gaps gives the limit. Alternatively one may take the disk small enough to contain just \(\Lambda\) of the limiting spectrum and its boundary free of it. This argument also bounds the number of candidate germs near zero by the size of the corresponding finite spectral group. Indeed the determinant near an isolated limiting \(D\) value has order its multiplicity by the mass derivative, so the number of roots counted with multiplicities is constant on a fixed contour for small \(a\).

To prove the assertion fix a germ and one such index. Work at small positive \(a\) where \(\lambda(a)>1/4\). Regular old scattering on \(Y_{a,b,\tau}\) is an analytic Fredholm system at this energy, invertible exactly off the cusp coincidences by Section~\ref{sec:3}. At the cone use the regular form space. On compact interior parameter neighborhoods it is a fixed space in the \(y\) chart, with analytic mass forms and compact mass embedding. The mean grows at most \(C(1+\sqrt y)\) on the energy unit ball by Cauchy--Schwarz from a section, and the density decays exponentially uniformly there, including with parameter derivatives on smaller complex disks. Nonconstant tails obey the angular estimate. Thus finite reduction and the analytic inverse argument of Section~\ref{sec:13} work here also in several variables. If an invertible point with a nonzero tested channel exists, both properties hold off proper analytic sets locally (clear finite determinants). Indeed the nonidentities propagate on a connected region along chains of overlapping charts, since nonzero analytic germs have dense nonzero set and the solution agrees on invertible overlaps. Cone coefficient extraction can use a fixed high section or the regular radial factors. One such point gives the assertion for generic \((b,\tau)\) by fixing its \(a\) and then continuing in \(a\) for each of those parameters. More explicitly, on the fixed-angle slice the invertible locus with nonzero tested response is open, with complement locally contained in proper analytic zero sets. At each parameter pair in this locus both nonidentities persist as germs in \(a\) and hence on its connected interval, off isolated exceptions. Intersect the good sets of pairs over the countably many germs and indices. After fixing a pair, the union of the exceptional angles is again countable.

\paragraph{An invertible point.}
Here is the construction of the invertible point. Align the second cuff, \(\tau=0\), so that \(J\) persists. At some fixed \(b_1\in(0,b_0)\) the complete \(Y_{0,b_1,0}\) has no cusp eigenvalue \(\Lambda\). This follows directly from the good-phase sequence and \eqref{eq:21} on two pants for a \emph{fixed} value, which did not vary the twist. Hence its odd sector has none. For all sufficiently small positive \(a\) the odd sector at \(b_1\) still has no eigenvalue \(\lambda(a)\), by the no-mean port convergence in \eqref{eq:24}. For each such fixed \(a\) the odd-sector coincidences in \(b\) are therefore isolated by analytic continuation.

Fix one such small \(a\), avoiding the isolated exceptions in Section~\ref{sec:13}, and with transmission from the sewing cusp to the old cusps of a complete three-punctured sphere nonzero at \(\lambda(a)\). This last condition excludes at most isolated parameters. In old and new traveling power coordinates the scattering transmission of the three-punctured sphere is meromorphic in \(k\), by the finite Fredholm reduction of Section~\ref{sec:3} or the Dirichlet matrix of Section~\ref{sec:6}. It is not identically zero. Otherwise on a real interval at regular energies the scattering matrix would split off the sewing coordinate by symmetry or unitarity, and changing from the two powers to trace and flux would give the same split in \(M\), contrary to the zero-energy flux argument. To make this change one avoids the discrete Dirichlet spectrum, where the trace coordinates might fail. The \(D\) energy is nonconstant by \eqref{eq:29}. Indeed it tends to infinity at the thin end and is analytic throughout the angle interval. The conic two-old-cusp pant \(P_a\) at this value has no \emph{even} cusp eigenfunction by the choice of \(a\).

Now let \(b\downarrow0\) at this fixed \(a\). The limit of the receiving side is the disjoint union of \(P_a\) and an ordinary three-punctured sphere \(P_0\), with one new sewing cusp on each. We need a little care if \(P_0\) has an even cusp form. Choose \(a\) also to avoid its discrete cusp spectrum, possible by nonconstancy. In the even sector at \(\lambda(a)\) the old incoming data on the three old ends can be used to realize in the limit \emph{any} prescribed pair of incoming data on \(P_a\), including the one in Section~\ref{sec:13}. We supply the matching argument.

In power coordinates the two components have unitary scattering on all their ends, with no even cusp kernel. Give arbitrary old incoming amplitudes and let \(c=(c_P,c_0)\) be the incoming amplitudes at the two sewing ends. The corresponding outgoing amplitudes have the form \(R c+f\), \(R\) diagonal, with \(f\) linear in the old inputs. Use powers in the same period-one conformal heights at the sewing cusps. The long collar prescribes \(R c+f=\zeta S c\) with a common unit phase \(\zeta\), by \eqref{eq:27}. Here we take the minus powers \(A\) as inputs on every end, reversing the convention of Section~3 on all components at once. This is permissible because the inverse of a unitary scattering matrix is its adjoint. Choose any fixed \(\zeta\) avoiding the finitely many roots of \(\det(R-\zeta S)\), and a sequence \(b\downarrow0\) where the phase tends to this value. For a desired input on the old end of \(P_a\) and a desired \(c_P\), the first equation determines \(c_0\) by \(S_{12}\ne0\). The second can then be fulfilled by the two old inputs on \(P_0\), by its nonzero transmission (unitarity also gives nonzero transmission in the reverse direction). Thus the specified limiting channel is obtained.

The finite-\(b\) matching systems in this sector converge along the sequence to the invertible limiting one. Indeed cut the second neck at fixed sufficiently large conformal heights. The old radiation equations are unchanged, the regular cone on \(P_a\) is kept fixed in its end coordinates, the compact forms converge, the nonconstant derivative maps converge by \eqref{eq:24}--\eqref{eq:26} for the second neck, and the mean equations converge by \eqref{eq:27}. One may retain the two mean amplitudes as auxiliary unknowns. At the second sewing section \(H'\), write \(F_{\pm,b}\) for the mean solutions with leading powers \(y^{1/2\pm ik}\). For prescribed input \(c_j\), the outgoing coefficient is
\[
          \frac{u_0(H')-c_j F_{-,b}(H')}{F_{+,b}(H')}.
\]
The denominator tends to \((H')^{1/2+ik}\ne0\). Substitution in the derivative gives a bounded boundary row converging in norm, as does this output row.

The two cores with prescribed incoming powers at all open ends have bounded inverses by the construction of Section~\ref{sec:3}, and after solving them the sole remaining equations are the two just displayed. In block form the limiting map, with the incident sewing variables retained, is \((u,c)\mapsto (Lu-Jc,\,Bu+D_0c)\), where \(L\) is the direct sum of those two isomorphisms and \(B\) reads the unknown part of the outgoing sewing data. Its Schur complement is \(D_0+BL^{-1}J=R-\zeta S\). All blocks converge in operator norm, including the trace terms by the bounds after \eqref{eq:26}. The inverse series therefore applies on the whole product space. This step needs no uniform bound in the odd sector. Thus the even sector has no cusp kernel and the tested coefficient converges to the nonzero one on \(P_a\). Perturb \(b\) slightly if necessary to avoid the isolated odd coincidences, preserving the even properties. This constructs the claimed point. The receiving-channel assertion follows.

\paragraph{Conclusion of the proof.}
Choose now a fixed \((b,\tau)\) with this assertion for all the germs, and with \(Y_{0,b,\tau}\) cusp-free, possible by \(G(0,4)\) and Section~\ref{sec:2}. Suppose \(G(0,5)\) fails. Apply Sections 12 and 14 with this receiving surface. Choose a small \(a>0\) for which all the generic conclusions there and the receiving-channel assertion hold for the candidate germs. The disk and angle can be chosen in that order. As just proved the bounded \(D\) cluster near \(\Lambda\) contains only finitely many continued germs for sufficiently small angles. By varying \(z\) in \eqref{eq:28}, fix one simple \(D\) value and its normalized \(w\) on \(P_a\) giving analytic \(q\)-germs for infinitely many \(z\). The initial vector on \(Y\) is zero. At order \(d\) the forced term \eqref{eq:34} is on \(Y\) alone. The energy correction is zero by pairing on \(P_a\) with \(w\). Thus on \(P_a\) the order-\(d\) solution is homogeneous with old data zero, and its port mean pair belongs to a fixed line \(B_P=r A_P,\ |r|=1\), or is zero, by the real flux identity. On \(Y\) the forced equation and old data are the same for all those \(z\).

If the homogeneous old-zero space on \(Y\) with a free port mean is nonzero, it has a vector with a nonzero linear mean coefficient at the cone, since a regular cusp vector is excluded. By subtracting its multiple from a forced solution one obtains a forced solution regular in the mean. Pair it with the detecting regular channel of the receiving assertion. The old boundary terms vanish, as do all regular cone terms, leaving the nonzero product of \eqref{eq:34} with that channel's \(d\)-th trace. This is impossible. Here the force is a jump in the nonconstant derivative at the section. The extension into the cone itself uses regular modes, as follows directly from \eqref{eq:26} after subtracting the direct derivative map.

Otherwise the forced pair \((A_Y,B_Y)\) is fixed independently of \(z\). Even if the homogeneous data on \(P_a\) are zero, they satisfy \(B_P=rA_P\) for some fixed \(|r|=1\). Multiply the second row of \eqref{eq:28} by \(r-zS_{11}\) and use the first row to obtain
\[
          (r-z S_{11})B_Y=\big(zr S_{22}-z^2\det S\big)A_Y .
             \tag{35}\label{eq:35}
\]
This polynomial identity holds at infinitely many distinct phases. The constant and quadratic coefficients give \(B_Y=A_Y=0\) because \(r\ne0\) and \(S\) is unitary. This includes pure exchange and uses no division at an exceptional phase. Pairing with the same channel again contradicts \eqref{eq:34}. This proves \(G(0,5)\).

The order of quantifiers in this last step is important. The auxiliary aligned surfaces in the receiving-channel assertion give witnesses of analytic nonidentity, one for each continued \(D\) germ. They need not themselves be cusp-free at zero opening. The countable intersection in the \emph{two-dimensional} parameter range is made before choosing the persistent branch. Only afterwards are its limiting energy, the deep cut, a small generic angle and finally a single value working for infinitely many phases chosen. The section for testing a nonconstant port harmonic may be moved deeper because the regular harmonic line is one-dimensional with nonzero radial factor there.

This completes the proof of the main theorem. Indeed, Theorem~A propagates \(G(0,4)\) and \(G(0,5)\) to all the stated types. For these types the first alternative in Theorem~B is then impossible, so the exceptional locus is also locally null. All cones in this proof occurred in auxiliary boundary problems.\hfill\(\square\)

\section{Quantitative checks on the transmitted harmonic}\label{sec:16}

One can compute a lower bound for the Wronskian without resolving the difference between two nearly aligned traces. Take \(a>0,\ k>0\) real in \eqref{eq:24}, \(aH<\pi\), and \(f(H)=1\). Set \(x=\log y,\ F=y^{-1/2}f\). Then
\[
 F''+(k^2-Q)F=0,\qquad
 Q=\kappa^2 y^2+\lambda\big(1-(ay/\sinh ay)^2\big).
\]
In \(x\)-derivatives \(J=F'^2+k^2F^2\) satisfies \(|J'|\le QJ/k\). At \(-\infty\) write \(F=U\cos(kx)+V\sin(kx)+o(1)\) with the differentiated asymptote. The logarithmic representative of \(g\) is asymptotic to \(i\cosh(\pi k)F-\sinh(\pi k)F'/k\) by the upper half rotation. The Wronskian of the original functions in \(y\) equals that of the representatives in \(x\). Thus
\[
 W_n=k\sinh(\pi k)(U^2+V^2)
 \ \ge\ \frac{k\sinh(\pi k)}{H}
          \exp\left(-\frac{(\kappa^2+\lambda a^2)H^2}{2k}\right).
 \tag{36}\label{eq:36}
\]
Indeed \(J(\log H)\ge k^2/H\), and \(0\le1-(z/\sinh z)^2\le z^2\) for real \(z\). For \(|z|<1\) the upper bound follows by comparing \(\sinh^2 z/z^2\) with \(1/(1-z^2)\) coefficient by coefficient. For \(|z|\ge1\) it is immediate.

For the numerical bounds take \(k=1,\ H=1/4\). This is an ODE control, with no assumption that these cuts fit a particular collection of pants or that \(5/4\) is a cusp energy. For the real neck take \(T=32,\ \ell=\pi/32,\ b=\ell\cot(\ell H)<4\), so the conformal distance is \(63/2\). Here the ODE in \eqref{eq:22} has positive coefficient since \(\ell/\sin(\ell H)<4.01\) by the cubic sine bound, and the left side of \eqref{eq:23} exceeds \(1/7\) for the indicated harmonics. For the cone take \(a=1\) in \eqref{eq:36}. The resulting rational enclosures are shown below.

\begin{center}
\begin{tabular}{ccc}
\toprule
Harmonic \(n\) & Real inverse \(1/S_n(63/2)\) & Cone Wronskian \(W_n\) \\
\midrule
\(1\) & \((10^{-86},10^{-83})\) & \(>10\) \\
\(2\) & \((10^{-172},10^{-168})\) & \(>1/4\) \\
\bottomrule
\end{tabular}
\end{center}

The bounds use the alternating arctangent series in \(\pi=16\arctan(1/5)-4\arctan(1/239)\) (by tangent addition), the exponential series with a geometric tail, and \((1-x/1024)^{1024}\le e^{-x}\) for \(0<x<1024\). The normalization in \eqref{eq:34} also contains \(e^{-2\pi d C_3}\) and both surface traces enter its detection. The table supplies \emph{no} uniform lower bound on those traces. Their generic nonvanishing was an analytic question in Sections~\ref{sec:13}--\ref{sec:15}.

In addition to the tests in Section~\ref{sec:11}, the script checks the two-orientation inverse, a cancellation at alignment and its surviving coefficient, the sign of the rotation, \eqref{eq:30}, the differentiated weight in \eqref{eq:33}, \eqref{eq:32}, the four lowest corner projections, \eqref{eq:35} including pure exchange and a failed transmission control, the common-root rule on 100 rational systems with possible repeated roots, and the angular extraction on a polynomial of bidegree \((9,9)\). It also checks the cancellation on a single ray for \(q_+q_--u^2\) when \(q_\pm=u e^{\pm i\theta}\), and a moving-root expansion through degree eight for \(X+\xi X^2=u\). It does not check analytic continuation, sector uniqueness, spectral existence, or the quantifiers of the theorem. Additional checks test the highest angular coefficients through degree twelve, the polynomial identity in \eqref{eq:35}, the counting coefficients and the finite cover in Section~\ref{sec:17}.

\subsection{Independent interval checks of the transmission identity}

For the real neck in the table write \(p=e^{-\kappa T}\). The scaled off-diagonal derivative for each harmonic should satisfy
\[
       \frac{1}{p S_n(T-2H)}=\frac{W_n}{1-p^2g(H)^2}.
       \tag{37}\label{eq:37}
\]
Here \(g,W_n\) are evaluated at \emph{imaginary} \(a=-i\pi/32\), unlike \eqref{eq:36} in the table. The first expression uses a real initial-value problem. The second uses continuation from the upper half-plane. The script encloses both without using one as input to the other. For \(n=1,2\), respectively, the left sides lie in
\[
     (552.252219,552.252220),\qquad (19110.441278,19110.441279).
\]
The enclosures on the two sides overlap and the bound for the absolute difference divided by the lower bound for the real left side is less than \(10^{-8}\) in both cases.

For reproducibility, the real calculation propagates \((0,1)\) from \(H\) to \(T/2\). Reflection gives \(S_n(T-2H)=2S_n(T/2-H)S_n'(T/2-H)\) by multiplying the two transfer matrices. The script scales both factors by \(e^{-\kappa T/2}\) before multiplication. The complex calculation starts at \(y=4i\) with the solution
\[
 e^{-\kappa y}\sum_{j\ge0}c_j Z^j,\quad Z=e^{2i\ell y},\quad c_0=1,\qquad
 c_j=-\frac{\lambda \sum_{m<j}(j-m)c_m}{j(j+i\kappa/\ell)} ,
\]
where \(i=\sqrt{-1}\). This follows by using \(\ell^2\csc^2(\ell y)=-4\ell^2 Z/(1-Z)^2\). Here \(|Z|<1/2\) at the start and \(e^{-4i\kappa}=1\). For \(\lambda=5/4\), \(|c_j|\le1\) by direct inspection at 1 and by \(\lambda(j+1)/(2j)<1\) for \(j\ge2\). In the sum of absolute real and imaginary parts the value and derivative tails after degree 450 are each at most \(2\sum_{j>450}(14+j)2^{-j}<2^{-400}\). Continue down to \(iH\) and along the two segments to \(\pm H\). Normalize by the value at \(H\), reversing the derivative sign at \(-H\).

For a step from \(y_0\) by \(h\), put \(P(w)=h\ell\cot(\ell(y_0+hw))\). The Taylor recursions use \(P'=-P^2-(h\ell)^2\) and \(f_{ww}=((h\kappa)^2+\lambda P') f\). Each disk \(|w|\le4\) used in the test stays at distance at least \(1/16\) in the \(y\)-plane from \(32\mathbb Z\), with \(4|h|\le1\), checked for each step. By \(|\sin(x+iy)|^2=\sin^2 x+\sinh^2 y\) and the chord bound on the sine, the absolute potential is at most \(256(\pi/2)^2\). Hence \(|\kappa^2-\lambda V|<1024\), and on the disk the max norm of \((f,f_y/32)\) grows by at most \(e^{32}\) by integration along radii. Cauchy's estimates applied separately to \(f\) and \(f_y\) bound the remainders at \(w=1\) for the degree 128 polynomial and its differentiated polynomial by \(2^{55}M\,4^{-128}\) in the sum norm on real and imaginary parts, where \(M\) bounds both input entries before scaling. This includes the one-degree loss for \(f_y\). Errors are added anew at each step.

The implementation uses integer centers and radii in units \(2^{-400}\), with rounding outwards for each product, quotient and rational scaling. Reciprocal error uses the geometric series with ratio the radius times the sum norm of the center inverse, checked less than one. Exponentials use division by 2048, a degree 100 series with explicit tail bound, and eleven squarings. The comparison is a falsification test on two parameters, separate from the proof of \eqref{eq:25} for general lengths and modes.

\section{Consequences and the exceptional topology}\label{sec:17}

\subsection{A comparison of counting formulas}\label{sec:comparison}

Popov \cite[Theorem and Corollary~1]{Po} asserts an infinite discrete spectrum, with a linear lower bound in frequency, when the leading denominator \(b_1\) of the scattering determinant in \cite[(2.5)]{Po} exceeds \(4\). There is a discrepancy between two inputs to that argument. Write \(h\) for the number of cusps and \(V\) for the area. Integrate the combined count in \cite[(3.8)]{Po} against \(2tT e^{-tT^2}\,dT\). Integration by parts on the main terms gives, as \(t\downarrow0\),
\[
 \frac{V}{2\pi}\int_0^\infty r e^{-tr^2}\,dr
 -\frac h\pi\int_0^\infty e^{-tr^2}\log r\,dr
 -\frac{h\log 2+\log b_1}{2\sqrt{\pi t}}+o(t^{-1/2}).
\]
Indeed the derivative of \(T\log T\) is \(1+\log T\), and an \(o(T)\) remainder contributes \(o(t^{-1/2})\) by scaling. The integral counts the Gaussian sum over the discrete frequencies and positive resonance ordinates, up to bounded terms at low energies. A constant shift of the discrete squared frequencies also costs \(O(1)\) by the quadratic counting bound. In \cite[(3.5)]{Po} the numerator of the last explicit term for this sum is instead \((h+2)\log 2\). The two formulas are incompatible precisely when \(b_1\ne4\). In particular they cannot both be used in the range of the proposed lower bound.

Here is a direct way to see the overlap with our theorem. Use width-one coordinates at the cusps. If disjoint embedded horoballs have boundary lengths \(l_i\), then
\[
                         b_1\ \ge\ \prod_{i=1}^h l_i .
\]
Indeed in coordinates at cusp \(i\), an image of \(y>1/l_j\) by a transition matrix with lower left entry \(c\ne0\) has top height \(l_j/c^2\). Thus \(|c|\ge\sqrt{l_i l_j}\), including distinct lifts of the same cusp. After removal of the gamma factor, the \(ij\) entry of the scattering matrix is the sum of \(|c|^{-2s}\) over the corresponding double cosets with \(c\ne0\). Each determinant term consequently has denominator at least the displayed product, and cancellation can only increase the first surviving denominator.

For completeness, for real \(s>1\) sum the \(s\)-th powers of the heights in cusp \(i\) over left translation cosets. The orbit in a period strip has bounded height by the embedded horoball, and the number of points at heights in \([u,2u]\) is \(O(1/u)\) as \(u\downarrow0\), by disjoint disks of fixed small hyperbolic radius. These bounds are locally uniform in the starting point by distance comparison, so the sum solves the eigen-equation weakly at \(s(1-s)\). In cusp \(j\), integrating over one period unfolds the right translations for each nonzero \(c\) into
\[
 \int_{\mathbb R}\frac{y^s\,dx}{|c|^{2s}(x^2+y^2)^s}
 = |c|^{-2s} y^{1-s}\int_{\mathbb R}(1+x^2)^{-s}\,dx .
\]
The \(c=0\) term gives \(\delta_{ij}y^s\). Positivity bounds every nonconstant Fourier coefficient by the mean, excluding the growing solution. This identifies the scattering entries with the gamma factor in \cite[(2.5)]{Po}. Their determinant is not identically zero. Indeed changing the trace and flux coordinates of Section~\ref{sec:6} to \(y^s,y^{1-s}\) gives meromorphic entries (solve the finite linear equations, invertible for generic \(s\) by Section~\ref{sec:3}). On \(s=1/2+ik\) the matrix is unitary at regular points. For \(s>1\) uniqueness follows since the difference for fixed incoming terms would be square integrable at negative energy. Absolute convergence for \(s>1\) and the lower bound on \(|c|\) also give local finiteness of the denominators.

On each limiting three-punctured sphere there are three mutually tangent cusp neighborhoods of boundary length \(2\). In the ideal triangle with vertices \(0,1,\infty\), take \(y>1\) and the two horodisks of diameter one, and double. Shrink the neighborhoods to length \(3/2\). The strict separation persists on the old ends of two such pants joined along a sufficiently short cuff, by the compact polygon construction of Section~\ref{sec:1}. Hence \(b_1\ge(3/2)^4>4\) throughout an open family of four-punctured spheres. The main theorem gives finite discrete spectrum for almost every member. This disproves the stated sufficiency of \(b_1>4\) without a continuity assumption on \(b_1\).

\subsection{A fixed character across a handle}

\begin{thm}\label{thm:char}
In the types of the main theorem, generic absence with local nullity holds also for each fixed unitary character
\[
               \chi(\gamma)=\exp(i\beta\, [\gamma]\cdot v),
       \qquad v\in H_1(\overline X;\mathbb Z),\quad \beta\in\mathbb R ,
\]
where \(\overline X\) denotes the filled marked surface and the dot denotes algebraic intersection. In particular, on a single residual set of full local measure there is no cusp form for \emph{any} finite-order character trivial on the peripheral loops, or on any connected finite abelian cover unramified over the filled surface.
\end{thm}

\begin{proof}
A finite-order character as stated factors through integral homology modulo its order. Lift its coordinates in a symplectic basis to integers and use the unimodular intersection pairing. There are only countably many such characters. For a nonzero \(v\) absorb the common divisor in \(\beta\). A primitive class is represented by a nonseparating simple curve. To recall the construction, twists on the two generators of each handle implement Euclidean operations, reducing the class to \(\sum x_i a_i\) in disjoint handle curves. For distinct handles a band sum represents \(a_i+b_j\), where \(b_j\) is dual to \(a_j\). The twist transvection in \(a_i+b_j\) followed by the inverse transvections in \(a_i,b_j\) adds \(x_j\) to \(x_i\), up to the convention for the sign of a twist. This follows by adding the twisting curve once per signed intersection. The curves can avoid the punctures. Euclidean reduction and inversion of these moves give the desired curve.

Cut along it. The flat line is trivial on the cut surface, with just a constant unit scalar in the gluing. The character is trivial on the collar circles and at every cusp. Section~\ref{sec:2} works with this fixed transition throughout the marked length and twist chart. The form spaces have fixed unitary matching conditions and the same compactness estimates. In Section~\ref{sec:5} a parallel frame on the collar gives the identical variation and Fourier estimates. In \eqref{eq:13} use the trivialization of the limiting surface. To compare its two new ends in a common collar frame, replace \((Q,D)\) by \((UQ,UD)\), where \(U\) is a constant diagonal unitary with entries \(1,e^{\pm i\beta}\). Thus the scalar to use in Section~\ref{sec:7} is
\[
                         F_k(Uv_0,USv_0),\qquad v_0=(-r_2,r_1)^t .
\]
Here \(r,S\) are still the untwisted data on the cut surface. At the disconnected witness of Section~\ref{sec:8} both vectors are supported at end 2, so the scalar is multiplied by the square of a unit. It remains nonzero nearby and the section change commutes with \(U\). The trace lower bound, the common-phase elimination and the isometry argument are unchanged since \(U\) is unitary. The cut surface can be chosen cusp-free by the main theorem, with the small-spectrum property of Section~\ref{sec:4}. This excludes persistence and proves the assertion. The case \(v=0\) is the main theorem itself. On such an abelian cover the deck group preserves the eigenspace and the zero-mean conditions, permuting the lifts of each cusp. A nonzero character projection of a cusp eigenfunction descends as a twisted cusp form, with character trivial on peripheral loops. This proves the simultaneous assertion.
\end{proof}

There is also a statement with the surface held fixed. On \emph{every} surface of the main theorem having no untwisted cusp form, the exceptional characters in the torus \(\operatorname{Hom}(H_1(\overline X;\mathbb Z),S^1)\) lie in countably many real analytic hypersurface patches. Indeed represent the character parameters on the universal parameter space \(\mathbb R^{2g}\) by the connection \(d+i\sum t_j\alpha_j\). Here the real closed forms \(\alpha_j\) dual to a homology basis have compact support, obtained by taking a smooth normal bump of integral one times the normal coordinate differential in annuli about dual curves. The forms of Section~\ref{sec:2} are real analytic with fixed tails. On compact parameter sets the differentiated energy is bounded by a constant times energy plus mass by Cauchy--Schwarz. Thus a persistent patch would continue along a segment to the trivial character. The hypersurface argument of that section applies, and in genus zero the exceptional set is empty. In particular almost every such character works on each of these surfaces. This last assertion alone would not settle a prescribed finite-order character.

\subsection{What survives on a once-punctured torus}

\begin{thm}\label{thm:torus}
On a once-punctured torus \(X\) let \(\iota\) be its elliptic involution. For the trivial character, and simultaneously for the three nontrivial sign characters, the locus with an even cusp form is meagre and locally null. Parity is taken with the lift acting trivially on the fiber at the filled puncture. For every metric the odd spectrum is cuspidal and its counting function, with multiplicities, satisfies
\[
       N_-(T)=\#\{\lambda_{\rm odd}\le T^2\}
           \sim \frac{\operatorname{area}(X)}{8\pi}T^2=\frac{T^2}{4}.
\]
Generically the full discrete counting function has the same asymptotic for all four characters.
\end{thm}

\begin{proof}
Cut along one generator. On the resulting pant the symmetry interchanging the two equal cuffs within each half, followed by interchange of the halves, is an orientation-preserving involution. Choose corresponding cuff origins. It respects \(x_2=\theta-x_1\) for every twist, and acts on the cusp by half a turn. On the filled torus it fixes the puncture, the midpoint of the seam between the cuffs and the two solutions of \(2x_1=\theta\bmod 1\) on the glued cuff. There are no other fixed points, since the halves are interchanged and the other two seams are exchanged. The quotient \(O\) is a sphere with three points of angle \(\pi\) and one cusp, by counting Euler characteristics after filling.

The useful cover is obtained by taking all three half-turns independently. On the sphere minus the four distinguished points send the three small loops about the cone points to \(e_1,e_2,e_3\) in \(G=(\mathbb Z/2)^3\). The cusp loop maps to \(c=e_1+e_2+e_3\). In the resulting connected cover \(W\), filling over the cone points gives smooth disks. Put \(H=\ker(x_1+x_2+x_3)\) in \(G\). Then
\[
                  W/H=X,\qquad W/\langle c\rangle=Z
\]
where \(Z\) is a four-punctured sphere. In fact the first quotient is the unique double cover branched at the four points after filling. In the second the three cone monodromies are nonzero, the cusp monodromy is zero, and the compact Euler characteristic is \(4\cdot2-3\cdot2=2\). The cover \(W\to X\) is unramified even after filling, with group \(H\). It realizes the full mod-two homology cover since the filled torus has mod-two homology of order four.

All four sign problems therefore occur as the \(H\)-character spaces of scalar functions on \(W\). The element \(c\) lifts \(\iota\), commutes with \(H\), and fixes each filled cusp of \(W\), acting on its circle by half a turn. This is exactly the specified lift. An even cuspidal vector descends to a nonzero scalar cusp form on \(Z\), since zero angular mean is preserved under a finite circle covering. Conversely a cusp form on \(Z\) lifts to a \(c\)-invariant one on \(W\), and some \(H\)-character projection is nonzero.

We check that variation of \(Z\) sees both real parameters. In a small marked chart the map \(X\mapsto Z\) is real analytic. The polygons above give analytic holonomies for \(X\) and an analytic lift of its half-turn (use the rotation about the lifted seam midpoint). They generate the holonomy of \(O\). The subgroup defining \(Z\) is fixed by the topological monodromy, so its marked generators are fixed words locally. Read off length and twist as in Section~\ref{sec:1}. Each fiber is at most countable. Indeed \(Z\) has only finitely many orientation-preserving isometries, since they extend across the cusps by removability, permute the four filled points, and a conformal automorphism of the sphere fixing three points is the identity. For the sphere coordinate see Section~\ref{sec:9}. Only finitely many quotients by the deck group \(G/\langle c\rangle\) can therefore occur, and each determines the double cover \(X\) up to isometry. There are countably many markings, as is seen by recording the images of a finite cutting system of arcs up to isotopy. If the maximal rank in an open chart were less than two, it would be constant on a smaller open set and the implicit function theorem would give a positive-dimensional fiber. Thus the critical set is locally contained in a proper analytic zero set. Off it a local diffeomorphism pulls back the meagre null locus for \(Z\) to a meagre null set. This proves the even assertion.

Odd sections have zero mean on the cusp. Their form space embeds compactly by Section~\ref{sec:2}. Cut at a small circumference \(b\) and along the seams and cuff. On the compact part, one half pant is a fundamental region for \(\iota\) up to the cuts. In a parallel frame the odd form lies between Dirichlet and free boundary conditions there. For the lower count extend zero-trace functions by oddness and by zero on the cusp. For the upper count forget the boundary identifications and keep a separate free tail with zero mean. The factor two in both core forms cancels in the Rayleigh quotient.

On a compact half pant of area \(A\) both counts are \(AT^2/(4\pi)+o(T^2)\) by the elementary compact Weyl law. Here is a bracketing justification. In the half-plane the energy is Euclidean and the mass has smooth positive density. Interior grid squares of side \(s\) with density bounded above and below by its extrema have the claimed leading coefficients by counting quarter disks of lattice points. For the upper bound use a collar of width \(O(s)\) at the boundary, covered by \(O(1/s)\) patches uniformly bi-Lipschitz to squares of side \(s\), with bounded overlap. Straighten the finitely many smooth sides and use quadrant charts at the right angles. Take as interior squares all grid squares with closure in the region. Only points within \(\sqrt2s\) of its boundary can be left over. For \(0<\eta<1\) annihilate the Neumann modes through \((1+\eta)T^2\) on the interior squares and through \(C T^2/\eta\) on the boundary patches. The mass of any such vector is bounded by its total energy times \(((1+\eta)^{-1}+C_0\eta/C)/T^2\), by summing the local inequalities. Take \(C>2C_0\). The number of patch conditions is \(O(s^{-1}(1+sT/\sqrt\eta)^2)\) by comparison with squares. Divide by \(T^2\), let \(T\to\infty\), then \(s\to0\) and \(\eta\to0\). Interior Dirichlet squares give the lower bound by zero extension. These dimension comparisons follow directly by projection on the low eigenspaces.

On the tail, cut the distance coordinate at the integers. On \([j,j+1]\) the circumference is comparable to \(b_j=b e^{-j}\), so the free count with zero mean is bounded by the number of \(m\ge0,\ n\ne0\) with \(m^2+n^2/b_j^2\le C T^2\), by Fourier separation on the product cylinder. This is \(O((1+T)b_j T)\), also when no mode fits. Summing and then sending \(b\) to zero gives the asserted odd coefficient. For the even spectrum the bracketing argument of Section~\ref{sec:1} leaves only finitely many discrete eigenvalues when there are no even cusp forms. This proves the full counting assertion.
\end{proof}

\paragraph{Scope of the formal proofs.}
The Lean~4 companion proves finite statements used in the reductions, including the cut count, eigenbasis separation, a split-polynomial common-root implication and the phase elimination. Its zero-set and angular tests concern polynomial models. The spectral, geometric and analytic arguments, including the two base cases and the consequences in this section, are paper proofs. The interval checks of Section~\ref{sec:16} are separate from both the kernel proofs and the existence argument.

\clearpage
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.


\begin{thebibliography}{99}
\bibitem{CdV} Y. Colin de Verdi\`ere,
\href{https://doi.org/10.5802/aif.917}{Pseudo-laplaciens II},
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{33} (1983), no.~2, 87--113.

\bibitem{JC} C. Judge,
\href{https://doi.org/10.1090/S0894-0347-1995-1273415-6}{On the existence of Maass cusp forms on hyperbolic surfaces with cone points},
\emph{J. Amer. Math. Soc.} \textbf{8} (1995), no.~3, 715--759.

\bibitem{JL} C. Judge,
\href{https://doi.org/10.1007/s00039-002-8239-7}{Tracking eigenvalues to the frontier of moduli space II: Limits for eigenvalue branches},
\emph{Geom. Funct. Anal.} \textbf{12} (2002), no.~1, 93--120.

\bibitem{PS85} R. S. Phillips and P. Sarnak,
\href{https://doi.org/10.1007/BF01388610}{On cusp forms for co-finite subgroups of \(\mathrm{PSL}(2,\mathbb R)\)},
\emph{Invent. Math.} \textbf{80} (1985), no.~2, 339--364.

\bibitem{Po} D. A. Popov,
\href{https://doi.org/10.4213/im9649e}{Resonances and discrete spectrum of the Laplace operator on hyperbolic surfaces},
\emph{Izv. Math.} \textbf{89} (2025), no.~5, 1024--1039.

\bibitem{HJ} L. Hillairet and C. Judge,
\href{https://doi.org/10.4007/annals.2018.187.2.1}{Hyperbolic triangles without embedded eigenvalues},
\emph{Ann. of Math.} (2) \textbf{187} (2018), no.~2, 301--377.

\bibitem{JP} C. M. Judge and R. S. Phillips,
\href{https://doi.org/10.1215/S0012-7094-97-08810-4}{Dissolving a cusp form in the presence of multiplicities},
\emph{Duke Math. J.} \textbf{88} (1997), no.~2, 267--280.

\bibitem{Mo} S. Mondal,
\href{https://doi.org/10.1093/imrn/rnv092}{On topological upper-bounds on the number of small cuspidal eigenvalues of hyperbolic surfaces of finite area},
\emph{Int. Math. Res. Not. IMRN} \textbf{2015} (2015), no.~24, 13208--13237.

\bibitem{PR} Y. N. Petridis and M. S. Risager,
\href{https://doi.org/10.1112/S0025579312001118}{Dissolving of cusp forms: higher-order Fermi's golden rules},
\emph{Mathematika} \textbf{59} (2013), no.~2, 269--301.

\bibitem{PS} R. S. Phillips and P. Sarnak,
\href{https://doi.org/10.1090/S0894-0347-1992-1127079-X}{Perturbation theory for the Laplacian on automorphic functions},
\emph{J. Amer. Math. Soc.} \textbf{5} (1992), no.~1, 1--32.

\bibitem{Sa} P. Sarnak,
\href{https://doi.org/10.1090/S0273-0979-03-00991-1}{Spectra of hyperbolic surfaces},
\emph{Bull. Amer. Math. Soc.} (N.S.) \textbf{40} (2003), no.~4, 441--478.

\bibitem{Wo} S. A. Wolpert,
\href{https://doi.org/10.2307/2946582}{Disappearance of cusp forms in special families},
\emph{Ann. of Math.} (2) \textbf{139} (1994), no.~2, 239--291.
\end{thebibliography}
\end{document}